\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={},pdftitle={Uniform ultrafilters, thin sets and gaps}]{hyperref}
\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother
\renewenvironment{abstract}
  {\par\medskip\noindent\textbf{Abstract}\par\nobreak\smallskip\noindent\ignorespaces}
  {\par\medskip}
\setlist{nosep,leftmargin=2em}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\bfseries}{}{.55em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\newtheoremstyle{upright}{7pt}{7pt}{\normalfont}{}{\bfseries}{}{.55em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{upright}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{question}{Question}[section]
\newcommand{\Pow}{\mathcal P}
\newcommand{\U}{\mathbb U}
\newcommand{\kk}{\kappa}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\diff}{\mathbin{\triangle}}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\unb}{\operatorname{add}}
\newcommand{\bb}{\mathfrak b}
\newcommand{\dd}{\mathfrak d}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\pre}{\preccurlyeq}
\newcommand{\leev}{\leq^*}
\newcommand{\J}{\mathcal J}
\newcommand{\R}{\mathcal R}
\newcommand{\ppx}{\operatorname{pp}}
\newcommand{\cov}{\operatorname{cov}}
\newcommand{\sep}{\operatorname{Sep}}
\newcommand{\HH}{\mathbb H}
\newcommand{\DD}{\mathbb D}
\newcommand{\PP}{\mathbb P}
\newcommand{\lh}{\operatorname{lh}}
\newcommand{\cc}{\mathfrak c}

\newcommand{\AuthorName}{Márton Hraboczki}
\newcommand{\PaperDate}{January 1, 2027}
\hypersetup{pdfauthor={\AuthorName}}
\begin{document}

\begin{center}
{\fontsize{17}{21}\selectfont\bfseries Uniform ultrafilters, thin sets and gaps\par}
\vskip 10pt
{\large\AuthorName\par}
\vskip 4pt
{\normalsize\PaperDate\par}
\end{center}

\begin{abstract}
Let $\U_\nu=\Pow(\nu)/[\nu]^{<\nu}$. We prove that if
$\U_\omega\cong\U_\mu$ for an uncountable cardinal $\mu$, then
$\bb=\mu^+$. Thus at most one uncountable cardinal can have this
property. The isomorphism also yields refinements that preserve every
subgap and have the strong Q property on each side.
Assuming $\cf\mu=\omega<\mu$ and $2^\mu=\mu^+$, we construct a ccc
extension in which $\bb=\dd=2^\omega=2^\mu=\mu^+$ but the algebras
are not isomorphic. In this extension, for systems with at most $\mu$
vertices and at most $\mu$ labels per vertex, every countable list of trace prescriptions
can be realized by a single almost disjoint refinement that preserves
all separation tests. We use the $\sigma$-algebra
generated by rectangles to determine the shortest length of a list
that no single refinement realizes. For systems with uncountably many copies on some side, this length is $\aleph_2$ if each side has at most $\aleph_1$ copies, and $\aleph_1$ otherwise. Finally, for $\kk<\mu$ with
$\U_\kk\cong\U_\mu$, we prove $\dd_{\cf\kk}>\mu$ unless $\kk$
is a singular aleph fixed point.
\end{abstract}

\begingroup\small
\noindent\textbf{AI disclosure}\par\nobreak
\noindent The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.\par
\endgroup
\medskip

\begingroup\small
\par\endgroup

\setcounter{tocdepth}{1}
\medskip
\pdfbookmark[1]{Contents}{tocpage}
\begin{center}\textsc{Contents}\end{center}
\begingroup\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.1em}}
\renewcommand{\numberline}[1]{\makebox[2.1em][l]{#1.}}
\@starttoc{toc}
\makeatother
\endgroup

\clearpage
\section{The uniform Katowice problem}\label{intro}

Can the space of uniform ultrafilters on an uncountable cardinal
$\mu$ be homeomorphic to $\omega^*$? This is Question~37 of Hart and
van Mill \cite{HvM}, a special case of Nyikos's Problem~2 \cite{Ny}.
A uniform ultrafilter on $\nu$ contains only sets of size $\nu$.
By Stone duality the question asks whether it is consistent that
$\U_\omega\cong\U_\mu$, where
\[
                        \U_\nu=\Pow(\nu)/[\nu]^{<\nu}.
\]
Both the base set and the ideal vary. The classical Katowice problem
keeps the finite ideal on both sides. Poór and Zhang \cite{PZ}
settled that comparison for $\omega$ and $\omega_1$.

We work in ZFC. Write $\bb$ and $\dd$ for the bounding and dominating
numbers on $\omega^\omega$ under eventual domination. Let $\mathfrak p$
be the least size of a family of infinite subsets of $\omega$ whose
finite intersections are infinite but which has no infinite
pseudointersection. Put $\cc=2^\omega$.

\begin{thm}\label{main}
If $\mu>\omega$ and $\U_\omega\cong\U_\mu$, then
\[
   \cf\mu=\omega,\qquad
   \mathfrak p=\aleph_1<\mu<\bb=\mu^+\leq\dd\leq 2^\omega=2^\mu.
\]
\end{thm}

Thus $\bb$ determines the only possible uncountable partner of
$\omega$. This is a different uniqueness question from the one
considered by van Douwen \cite{Dv}. He showed that at most one
finite $n$ can have $\U_{\aleph_n}$ isomorphic to some $\U_\nu$
with $\nu\ne\aleph_n$ \cite[comments on Question 37]{HvM}.
We fix $n=0$ and bound the number of partners.

\medskip\noindent\textbf{Two bounds on $\bb$.}
Partition the underlying set into countably many large rows. A set is
thin if it is small in each row. Its class belongs to the common
annihilator of the row classes, an order preserved when an isomorphism transports the row classes.
On $\omega$ the least size of an unbounded family in this order is
$\bb$. On $\mu$ a scale gives an unbounded family of size $\mu^+$.
For the reverse inequality we use arbitrary traces on disjoint sets,
as in \cite{St,PZ}. A pairing argument converts the error of one
simultaneous trace into a common bound for partial transversals
(Theorem~\ref{common}). The last point of a support below a given
integer then gives $\mu<\bb$.

\medskip\noindent\textbf{Which information can coincide?}
For two sides of a gap, can every set be replaced independently by
one of many smaller sets without changing which subfamilies can be
separated? For a concrete example let $T=2^{<\omega}$. Associate
with each binary branch $x$ having infinitely many zeros and ones
the two sets
\[
       A_{x,d}=\{x\rest n:n<\omega,\ x(n)=d\}\quad(d=0,1).
\]
A separator for the two sides over an uncountable set of branches
would predict the next bit of each branch eventually. A predictor
can do this on only countably many branches. We will preserve this
obstruction for every uncountable subfamily, even after independent
choices of pieces. Section~\ref{meet} turns it into a continuous
coloring of pairs.

An isomorphism would yield simultaneous refinements with arbitrary
traces on each side. Theorem~\ref{model} gives a model in which
the cardinal equalities and tower lengths hold, and all separation
tests survive with almost disjoint pieces. Even the annihilators
have isomorphic cofinal chains, although their full orders are
nonisomorphic. The order of choices matters. In this model, given countably
many trace prescriptions we can choose a single refinement
realizing them all. When a side has uncountably many copies, a single prescription
of full and empty traces can rule out any given $\mu$ refinements
(Theorem~\ref{count}).

How long a list can be prescribed before choosing the refinement?
The answer depends only on the number of copies on each side.
Theorem~\ref{length} reduces the question to generation by rectangles.
On the binary tree with $\aleph_1$ branches and countably many
labels, every list of $\aleph_1$ assignments of limits can be accommodated,
but some list of $\aleph_2$ cannot (Corollary~\ref{gapcount}).
The uniform question remains open.

\medskip\noindent\textbf{Larger base cardinals.}
For a regular infinite $\theta$, let $\bb_\theta$ and $\dd_\theta$
denote the least sizes of an unbounded and a dominating family in
$(\theta^\theta,\leev)$, respectively. Exceptions in $\leev$ are
bounded in $\theta$. Write $A=_\nu B$ and $A\subseteq_\nu B$ for
equality and inclusion modulo sets of size $<\nu$, using $=^*$ and
$\subseteq^*$ for finite errors.

\begin{thm}\label{general}
Suppose $\kk<\mu$ and $\U_\kk\cong\U_\mu$. Then
$\theta=\cf\kk=\cf\mu$, $2^{<\theta}\leq\kk$, $2^\kk=2^\mu$, and
\[
 \begin{cases}
  \bb_\theta\leq\mu^+,\quad \dd_\theta>\mu
       &\text{if }\kk=\theta,\\
  \bb_\theta\leq\kk^+
       &\text{if }\kk>\theta .
 \end{cases}
\]
\end{thm}

The common cofinality and the equality of powers are classical
\cite[Question 37]{HvM}. Sections~\ref{thin}--\ref{conseq} prove
both theorems. Sections~\ref{systems}--\ref{forcing} treat
refinements and construct the model. The final three sections
compute cofinalities and strengthen the bound for $\dd_\theta$.
Corollary~\ref{dstrong} gives $\dd_\theta\geq\kk^+$ in all cases
and $\dd_\theta>\mu$ when $\kk$ is not a singular aleph fixed
point. Corollary~\ref{fixedcor} specifies which covering equalities
would have to fail for an exception to occur. In particular, at
uncountable cofinality the bound holds up to the next aleph fixed
point (Corollary~\ref{nextfixed}).

\section{Thin sets and their upper bounds}\label{thin}

Fix an infinite cardinal $\nu$ and let $\theta=\cf\nu$. Let $X_i$,
$i<\tau$, be pairwise disjoint sets of size $\nu$ in $\nu$, where
$\theta\leq\tau\leq\nu$. Define
\[
 \J_{\nu,\tau}
   =\{[D]\in\U_\nu:(\forall i<\tau)\ \abs{D\cap X_i}<\nu\}.
\]
Call a representative of such an element \emph{thin}. This ideal
is the common annihilator of the row classes $[X_i]$ and is therefore
preserved by any isomorphism taking those classes to the new rows.
For upper bounds we may work on the union of the rows, adding its
complement to all bounds. Write $\unb J$ for the least size of an
unbounded subset of $J$, and $\cof J$ for the least size of a cofinal
subset. The order throughout is the quotient order.

\begin{thm}[Number of rows]\label{add}
For $\nu=\theta$ we have $\unb\J_{\theta,\theta}=\bb_\theta$.
For singular $\nu$ we have
\[
 \unb\J_{\nu,\tau}=
 \begin{cases}
   \min\{\bb_\theta,\nu^+\} &\tau=\theta,\\
   \theta^+ &\theta<\tau<\bb_\theta,\\
   \theta &\bb_\theta\leq\tau\leq\nu.
 \end{cases}
\]
At $\tau=\theta$ the result holds for the common annihilator of
\emph{any} disjoint sequence of nonzero elements of length $\theta$.
\end{thm}

\begin{proof}[Reduction to disjoint rows and the regular case]
For the last assertion, at step $i<\theta$ one can discard overlaps
with all earlier representatives. Each deletion has size $<\nu$.
When $\nu=\theta$, enumerate each row in type $\theta$. The unions
of initial segments of lengths $f(i)$, for $f\in\theta^\theta$,
form a cofinal family by regularity. Their comparison in the quotient
is exactly eventual comparison of lengths. In particular
$\cof\J_{\theta,\theta}=\dd_\theta$ as well.
\end{proof}

Suppose henceforth in this section that $\nu$ is singular. Fix
strictly increasing infinite cardinals $\rho_a$, $a<\theta$,
cofinal in $\nu$ with $\rho_0\geq\theta$. For a thin set $D$ write
\[
 p_D(i)=\min\{a<\theta:\abs{D\cap X_i}\leq\rho_a\}.
\]
The following bound allows the choice of representatives to be
arbitrary.

\begin{lem}[Section sizes]\label{profile}
Let $\sigma\leq\nu$ and let $D_\xi$, $\xi<\sigma$, be thin.
Their classes have a common upper bound in $\J_{\nu,\tau}$ if and
only if there are $g:\tau\to\theta$ and $c_\xi<\theta$ such that
\begin{equation}\label{max}
   p_{D_\xi}(i)\leq\max\{g(i),c_\xi\}
       \qquad(i<\tau,\ \xi<\sigma).
\end{equation}
\end{lem}
\begin{proof}
For a thin upper bound $D$, take $g=p_D$ and choose $c_\xi$ with
$\abs{D_\xi\setminus D}\leq\rho_{c_\xi}$. Conversely raise $g(i)$,
if necessary, so that $i<\rho_{g(i)}$. On row $i$ take
\[
 D\cap X_i=\bigcup_{\substack{\xi<\sigma,\ \xi<\rho_{g(i)}\\
                              p_{D_\xi}(i)\leq g(i)}}(D_\xi\cap X_i).
\]
Its size is at most $\rho_{g(i)}$. Include every point outside
the rows in $D$. Fix $\xi$ and choose $a\geq c_\xi$
with $\xi<\rho_a$. Whenever $g(i)\geq a$ the section of $D_\xi$ is
included. For every other row, $i<\rho_a$ and the section has size at
most $\rho_a$ by \eqref{max}. Thus the total omission costs at most
$\rho_a\cdot\rho_a<\nu$, even if $\tau=\nu$.
\end{proof}

All functions $p:\tau\to\theta$ can be realized by taking exactly
$\rho_{p(i)}$ points in row $i$. For $\tau=\theta$, condition
\eqref{max} is equivalent to a common eventual bound. In one direction
increase $g(i)$ to at least $i$. In the other, bound the values
on each exceptional initial segment by one constant. To go beyond
families of size $\nu$ we need one additional ingredient.

\begin{lem}[Scale bound]\label{scale}
There is a sequence $(D_\alpha:\alpha<\nu^+)$ of thin sets for
$\theta$ rows such that every thin upper bound covers at most $\nu$
members modulo sets of size $<\nu$.
\end{lem}
\begin{proof}
Use Shelah's scale theorem, in the form of \cite[Fact 2.3]{Rin}
for uncountable cofinality and \cite[Theorem 31]{Hay} for countable
cofinality. Take regular $\lambda_i>\theta$, $i<\theta$, strictly
increasing and cofinal in $\nu$, and a $<^*$-increasing cofinal
scale $(h_\alpha:\alpha<\nu^+)$ in $\prod_{i<\theta}\lambda_i$.
Passing to cofinally many coordinates as necessary preserves
cofinality of the scale, by extending a test function by zero.
Partition $X_i$ into $\nu$ blocks $L_{i,\gamma}$ of size $\lambda_i$.
Let
\[
       D_\alpha\cap X_i=
            \bigcup_{\gamma\in\ran h_\alpha} L_{i,\gamma}.
\]
This section has size exactly $\lambda_i$. For thin $D$ set
$F_i=\{\gamma:D\cap L_{i,\gamma}\ne\varnothing\}$, of size $<\nu$.
If $D_\alpha\subseteq_\nu D$, then $\ran h_\alpha\subseteq F_i$
for every sufficiently large $i$, since one missed block costs
$\lambda_i$ points.

For fixed $i$ the function with value
$\sup(F_i\cap\lambda_j)+1$ when $\abs{F_i}<\lambda_j$, and zero
otherwise, belongs to the scale product by regularity. If
$\ran h_\alpha\subseteq F_i$, this function eventually strictly
dominates $h_\alpha$. Such $\alpha$ are bounded in $\nu^+$ by
cofinality and monotonicity of the scale. Taking the union over
$i<\theta$ preserves boundedness in $\nu^+$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{add} for singular $\nu$]
For $\tau=\theta$, the lower bound follows from Lemma~\ref{profile}.
The upper bounds follow from an unbounded family of section sizes
and Lemma~\ref{scale}. Necessity in Lemma~\ref{profile} has no
restriction on the size of the family.

Now let $\tau>\theta$. Fewer than $\theta$ thin sets have thin union.
For a family of length $\theta$, transpose the array of section
sizes, writing $q_i(\xi)=p_{D_\xi}(i)$. Then \eqref{max} is equivalent
to a common eventual bound for the $\tau$ functions $q_i$ on
$\theta$. Indeed $c_\xi$ may be raised to at least $\xi$, and
conversely each bounded initial segment of exceptions can be absorbed
in $g(i)$. Hence $\theta$ members can be unbounded exactly when
$\tau\geq\bb_\theta$.

Finally fix injections $e_\beta:\beta\to\theta$ for $\beta<\theta^+$.
For $\xi<\theta^+$ prescribe $p_{D_\xi}(\beta)=e_\beta(\xi)$ if
$\xi<\beta<\theta^+$, and zero otherwise. If \eqref{max} held,
$\theta^+$ many $\xi$ would satisfy $c_\xi\leq a$ for one $a<\theta$.
Take $\theta$ of these indices and choose $\beta<\theta^+$
strictly above them all. Their
distinct values under $e_\beta$ cannot all be at most
$\max\{a,g(\beta)\}<\theta$. This supplies the remaining upper bound.
\end{proof}

\section{Traces and partial transversals}\label{transversals}

A family $(b_i:i\in I)$ of positive elements of a Boolean algebra
has the \emph{strong Q property} if for every choice $c_i\leq b_i$
there is one $c$ with $c\wedge b_i=c_i$ for all $i$. Testing full
and empty traces shows that the $b_i$ are disjoint. In $\U_\kk$
a family of representatives $(S_i:i\in I)$ with this property
is called a \emph{strong Q-sequence at $\kk$}. Equivalently, for
every $z_i\subseteq S_i$ there is $x\subseteq\kk$ such that
$x\cap S_i=_\kk z_i$ for every $i$. For $\kk=\omega$ see \cite{St}.
Pairwise disjoint representatives always suffice, by taking a union.

The next criterion serves two purposes. Here we use it to obtain
disjoint representatives of short sequences. In Section~\ref{systems}
we will need to remove many finite intersections at once.

\begin{lem}[Deletion criterion]\label{del}
Let $\nu$ be singular and $\abs V\leq\nu$. Let $(A_v:v\in V)$ be
sets, and let $\mathcal F$ consist of nonempty finite subsets of $V$.
There are $A'_v\subseteq A_v$ with $\abs{A_v\setminus A'_v}<\nu$
and $\bigcap_{v\in F}A'_v=\varnothing$ for all $F\in\mathcal F$
if and only if there are infinite cardinals $\eta_v<\nu$ such that
\begin{equation}\label{rank}
     \abs{\bigcap_{v\in F} A_v}\leq\max_{v\in F}\eta_v
                                    \qquad(F\in\mathcal F).
\end{equation}
\end{lem}
\begin{proof}
For necessity bound each deletion by an infinite cardinal below
$\nu$. Each forbidden intersection is covered by the finitely
many corresponding deletions.

For sufficiency index $V$ by distinct ordinals below $\nu$.
Choose increasing infinite cardinals $\rho_a$, $a<\cf\nu$,
cofinal in $\nu$. Assign each $v$ a stage $a(v)$ with both its
index and $\eta_v$ below $\rho_{a(v)}$. Order the vertices first
by stage and then by index. For every $F\in\mathcal F$ remove
its original intersection from its last vertex. A vertex at stage
$a$ has at most $\rho_a$ predecessors, hence is last in at most
$\rho_a$ finite sets. By \eqref{rank} each deletion at this vertex
costs at most $\rho_a$, so the total cost is at most $\rho_a<\nu$.
\end{proof}

\begin{lem}\label{trace}
Let $\Phi:\U_\mu\to\U_\kk$ be an isomorphism. Representatives of
the images of a disjoint family of $\mu$-sized sets form a strong
Q-sequence at $\kk$. Every strong Q-sequence at $\kk$ of length
at most $\kk$ has disjoint representatives obtained by deletions.
\end{lem}
\begin{proof}
The first assertion follows from invariance of the strong Q property
under Boolean isomorphisms. For the second, pairwise intersections
are small. If $\kk$ is regular simply remove earlier overlaps.

Suppose $\kk$ is singular and index the family by an initial ordinal
at most $\kk$. Take increasing infinite cardinals $\sigma_a$, $a<\cf\kk$,
cofinal in $\kk$, with $\sum_{b<a}\sigma_b<\sigma_a$.
At stage $a$ take $\sigma_a$ fresh points from each intersection
$S_i\cap S_j$ of size at least $\sigma_a$ with $i<j<\sigma_a$.
Process the at most $\sigma_a$ individual requests in initial
ordinal order, so fewer than $\sigma_a$ points are unavailable at
each step. Prescribe opposite bits at these points on $S_i,S_j$
and zero elsewhere on unassigned incidences. Use one realization.
For each $i$ choose $a(i)$ so that $i$ and its error size are below
$\sigma_{a(i)}$. At $a=\max\{a(i),a(j)\}$ the intersection must
have size $<\sigma_a$, since otherwise two error sets would cover
$\sigma_a$ witnesses. Apply Lemma~\ref{del} to all pairs with
$\eta_i=\sigma_{a(i)}$.
\end{proof}

Assume for the rest of the section that $\kk<\mu$ and
$\Phi:\U_\mu\to\U_\kk$ is an isomorphism. Write $\Psi$ for its
inverse and use the same letters for choices of representatives.
Partition $\mu$ into $\kk$ rows $X_i$ of size $\mu$. By
Lemma~\ref{trace} take disjoint $Y_i$ representing their images.
Write $X(x)$ and $Y(x)$ for the unions over $i\in x\subseteq\kk$.
Then
\[
    E(x)=\Psi(Y(x))\diff X(x)
        \quad\text{satisfies}\quad \abs{E(x)\cap X_i}<\mu
        \quad(i<\kk).
\]
With the finite ideal on a larger set the corresponding error is
countable \cite[Lemma 0.1]{PZ}. Here the row estimates allow
$\abs{E(x)}=\mu$. Instead of looking for a point outside the error,
we use its size in each row to construct a bound.

\begin{thm}[Simultaneous bound]\label{common}
Suppose $\kk<\mu$ and $\U_\kk\cong\U_\mu$. Let $(S_\xi:\xi<\mu)$ be any strong Q-sequence at $\kk$.
For every family of functions $f_\xi:S_\xi\to\kk$ there exist sets
$H_i\in[\kk]^{<\kk}$, $i<\kk$, such that
\begin{equation}\label{slalom}
   \abs{\{i\in S_\xi:f_\xi(i)\notin H_i\}}<\kk
      \qquad(\xi<\mu).
\end{equation}
The same assertion holds for shorter sequences.
\end{thm}
\begin{proof}
Fix bijections $b_i:\kk\to Y_i$ and put
$t_{\xi i}=b_i(f_\xi(i))$ and $T_\xi=\{t_{\xi i}:i\in S_\xi\}$.
Then $D_\xi=\Psi(T_\xi)$ is thin, since $T_\xi$ meets each $Y_i$
in at most one point. Pair the points in each $D_\xi\cap X_i$,
leaving at most one unpaired. Take $K_\xi$ consisting of one point
from each pair and no unpaired points. Use a single $x$ realizing
\[
         z_\xi=\{i\in S_\xi:t_{\xi i}\in\Phi(K_\xi)\}.
\]
Since $T_\xi$ is a partial transversal, we get
$\Phi(K_\xi)=_\kk T_\xi\cap Y(x)$. Hence
\[
      F_\xi=K_\xi\diff(D_\xi\cap\Psi(Y(x)))
             \quad\text{has size }<\mu .
\]
Off $E(x)\cup F_\xi$ the membership bit in $K_\xi$ on
$D_\xi\cap X_i$ is the constant $\mathbf 1_x(i)$. Thus each pair
has an endpoint in the error, and
\begin{equation}\label{pair}
 \abs{D_\xi\cap X_i}\leq
      2\bigl(\abs{E(x)\cap X_i}+\abs{F_\xi}\bigr)+1.
\end{equation}

Set $\eta_i=\max\{\kk,\abs{E(x)\cap X_i}\}<\mu$. On each row form
\[
 D\cap X_i=
       \bigcup_{\substack{\xi<\eta_i\\\abs{F_\xi}\leq\eta_i}}
                         (D_\xi\cap X_i).
\]
By \eqref{pair} this has size at most $\eta_i$. Fix $\xi$.
On a row where $\xi$ is omitted we have
$\eta_i\leq\max\{\kk,\abs\xi,\abs{F_\xi}\}$, so the same bound holds
for $\abs{D_\xi\cap X_i}$. There are only $\kk<\mu$ rows. Thus
$D_\xi\subseteq_\mu D$. For $W=\Phi(D)$ we have
$\abs{W\cap Y_i}<\kk$ and $T_\xi\subseteq_\kk W$ for all $\xi$.
Take $H_i=b_i^{-1}[W\cap Y_i]$.
Each missed value contributes a different point of $T_\xi\setminus W$,
so these sets satisfy \eqref{slalom}. Shorter sequences use the identical
construction with only the available indices.
\end{proof}

\begin{thm}[Singular smaller cardinal]\label{singbound}
Suppose $\kk$ is singular, $\theta=\cf\kk$, $\mu>\kk$ and
$\U_\kk\cong\U_\mu$. For any strong Q-sequence
$(S_\xi:\xi<\kk^+)$ at $\kk$ and any $p_\xi:S_\xi\to\theta$,
there is $q:\kk\to\theta$ such that
\[
      \abs{\{i\in S_\xi:p_\xi(i)>q(i)\}}<\kk
                \quad(\xi<\kk^+).
\]
\end{thm}
\begin{proof}
Use a scale $(h_\xi:\xi<\kk^+)$ at $\kk$ in regular cardinals
$\lambda_j$, $j<\theta$, as in Lemma~\ref{scale}. Pass to a cofinal
subsequence of coordinates so that there are nondecreasing infinite
cardinals $a_j<\lambda_j$ cofinal in $\kk$. This is possible by
fixing $(a_j)$ first and then choosing successive coordinates above
them. Restricting the scale preserves both eventual increase and
cofinality, by extending any test function by zero.

Apply Theorem~\ref{common} to $f_\xi(i)=h_\xi(p_\xi(i))$.
Using the resulting $H_i$, define
\[
  g(j)=\sup\left(\bigcup_{\substack{i<a_j\\\abs{H_i}\leq a_j}}
                    (H_i\cap\lambda_j)\right)+1
         \quad(j<\theta).
\]
This is below $\lambda_j$ by regularity. Put
$q_0(i)=\min\{j:i<a_j,\ \abs{H_i}\leq a_j\}$. For a tail of
$\xi<\kk^+$ choose $j_\xi$ such that $h_\xi(j)>g(j)$ whenever
$j\geq j_\xi$. If $p_\xi(i)=j\geq\max\{q_0(i),j_\xi\}$, then
$f_\xi(i)\notin H_i$. These exceptional $i$ form a small set by
\eqref{slalom}. Also $\{i:q_0(i)<j_\xi\}$ has size $<\kk$ since
it is contained in $a_{j_\xi}$. Thus $q_0$ suffices for the tail.

At most $\kk$ earlier supports remain. By Lemma~\ref{trace} choose
disjoint representatives inside them. Increase $q_0$ to at least
$p_\xi$ on the corresponding representatives. This does not spoil
any bound on the tail.
\end{proof}

For a fixed strong Q-sequence of length $\kk^+$ at a singular
$\kk$, the two conclusions \eqref{slalom} and Theorem~\ref{singbound}
are in fact equivalent, with universal quantification over the
functions. The proof just given uses the isomorphism only to obtain
\eqref{slalom}. Conversely, for $f_\xi(i)<\kk$ let $p_\xi(i)$ be
the first $j$ with $f_\xi(i)<\lambda_j$, and take
$H_i=\lambda_{q(i)}$. An arbitrary small subset of a singular cardinal
can be unbounded in it. The scale is what allows us to replace those
sets by bounded initial segments.

\section{Bounds, towers and the order of the annihilator}\label{conseq}

\begin{proof}[Proof of Theorem~\ref{general}]
The least size of a family without a supremum in $\U_\nu$ is
$\cf\nu$. Smaller unions give suprema. For a partition into $\cf\nu$
sets of size $\nu$, any upper bound can be strictly reduced by deleting
a small subset of each row, of total size $\nu$. Use one point per row
when $\nu$ is regular and cofinally increasing sizes when it is singular.
This gives equality of the cofinalities. Also $\abs{\U_\nu}=2^\nu$
by taking unions from a partition into $\nu$ sets of size $\nu$.
Comparing the common annihilators of $\theta$ disjoint nonzero
elements in Theorem~\ref{add} gives the claimed bounds for $\bb_\theta$.

By applying Lemma~\ref{trace} to a partition of $\mu$ into $\mu$
sets of size $\mu$ we obtain a strong Q-sequence $(S_\xi:\xi<\mu)$
at $\kk$. If $2^\eta>\kk$ for some $\eta<\theta$, assign distinct
binary codes of length $\eta$ to $\kk^+$ of these sets. For each bit
take one simultaneous realization of the indicated full or empty
traces. On each set delete the errors over the $\eta$ bits, a set of
size $<\kk$. The remaining sets are disjoint by their codes, which
is impossible on $\kk$.

If $\kk=\theta$, let $f_\xi:\theta\to\theta$, $\xi<\mu$, be arbitrary.
Apply Theorem~\ref{common} to the functions $i\mapsto f_\xi(i)+1$
on $S_\xi$. By regularity $g(i)=\sup H_i<\theta$. For each $\xi$ we
have $g(i)>f_\xi(i)$ on an unbounded subset of $S_\xi$. Thus
$\dd_\theta>\mu$.
\end{proof}

\begin{prop}[Enumeration functions]\label{enum}
Let $\kk=\theta$ be regular and $\U_\theta\cong\U_\mu$, with
$\theta<\mu$. If $\bb_\theta\leq\mu$, then for \emph{every}
strong Q-sequence $(S_\xi:\xi<\mu)$ at $\theta$, writing
$e_\xi:\theta\to S_\xi$ for increasing enumerations, we have
\[
   \abs{\{\xi<\mu:e_\xi\leq^*h\}}<\bb_\theta
                \qquad(h\in\theta^\theta).
\]
\end{prop}
\begin{proof}
Otherwise take $\bb_\theta$ indices with a common bound $h$.
Index an unbounded family of nondecreasing functions $f_\xi$ by
these indices, using running suprema by regularity. Apply
Theorem~\ref{common} to $f_\xi$ restricted to $S_\xi$. For
$g(i)=\sup H_i$, the function
$m\mapsto\sup\{g(i):i\leq h(m)\}$ is an eventual upper bound for
all $f_\xi$. Indeed, eventually
$m\leq e_\xi(m)\leq h(m)$ and
$f_\xi(e_\xi(m))\leq g(e_\xi(m))$. This is a contradiction.
\end{proof}

\begin{lem}\label{lower}
If $\U_\omega\cong\U_\mu$ and $\mu>\omega$, then $\mu<\bb$.
\end{lem}
\begin{proof}
Use a strong Q-sequence $(S_\xi:\xi<\mu)$ at $\omega$ as in
the proof of Theorem~\ref{general}.
For arbitrary $f_\xi:\omega\to\omega$, $\xi<\mu$, first replace each
by its nondecreasing running maximum. For $n\in S_\xi$ put
$s_\xi(n)=\min(S_\xi\setminus(n+1))$. Apply Theorem~\ref{common}
to $n\mapsto f_\xi(s_\xi(n))$ on $S_\xi$. With the finite $H_n$ put
\[
             g(m)=\max\left(\{0\}\cup\bigcup_{n\leq m}H_n\right).
\]
For fixed $\xi$ and sufficiently large $m$, the last $n\in S_\xi$
with $n\leq m$ satisfies $f_\xi(s_\xi(n))\in H_n$. Since
$m<s_\xi(n)$, we get $f_\xi(m)\leq g(m)$. This gives a common
eventual bound.
\end{proof}

\begin{prop}[Tower lengths]\label{tower}
If $\U_\omega\cong\U_\mu$ and $\mu>\omega$, then for every uncountable regular
$\tau<\mu$ there is a strictly decreasing modulo finite sequence of
infinite subsets of $\omega$ of length $\tau$ with no infinite
pseudointersection. The successive differences form a strong Q-sequence.
\end{prop}
\begin{proof}
We adapt Nyikos's construction at $\aleph_\omega$
\cite[Theorem 6.1]{Ny}. We have $\cf\mu=\omega$ by Theorem~\ref{general}.
Partition $\mu$ into $\tau$ sets $P_i$ of size $\mu$. The tails
$A_\alpha=\bigcup_{\alpha\leq i<\tau}P_i$ decrease strictly modulo
small sets. Suppose $\abs D=\mu$ and $\abs{D\setminus A_\alpha}<\mu$
for all $\alpha<\tau$. These sizes have a common upper bound strictly
below $\mu$. Otherwise countably many stages would witness cofinality
in $\mu$, and a stage above them all would give a contradiction.
The union of the differences $D\setminus A_\alpha$ therefore has
size $<\mu$, although it equals $D$. Transport the tails by the
isomorphism. The difference at stage $i$ represents the image of
$P_i$, so Lemma~\ref{trace} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Theorem~\ref{general} gives $\cf\mu=\omega$, $2^\mu=2^\omega$ and
$\bb\leq\mu^+$. Lemma~\ref{lower} gives equality. Since $\mu$ is
uncountable of countable cofinality, $\omega_1<\mu$. Apply
Proposition~\ref{tower} with $\tau=\omega_1$. Countable families
with the strong finite intersection property have infinite
pseudointersections by a diagonal choice of distinct points, so
$\mathfrak p=\aleph_1$. The remaining inequalities follow from the definitions.
\end{proof}

The proof of Lemma~\ref{lower} uses a last point below an integer.
At an uncountable regular cardinal a bounded initial segment of a
support can have no last point. Proposition~\ref{enum} gives a
restriction in this case. We return to this issue in
Section~\ref{questions}.

The next observation explains why an agreement of cardinal
invariants need not identify the algebras. We will apply it to
the model of Section~\ref{forcing}.

\begin{prop}\label{tails}
Let $\kk,\mu$ have common cofinality $\theta$. Then
\[
  \J_{\kk,\theta}\cong\J_{\mu,\theta}\ \text{as orders}
             \quad\Longleftrightarrow\quad
  \U_\kk\cong\U_\mu\ \text{as Boolean algebras}.
\]
If $\cf\mu=\omega$, $\mu>\omega$ and
$\bb=2^\omega=2^\mu=\mu^+$, the orders $\J_{\omega,\omega}$ and
$\J_{\mu,\omega}$ always have isomorphic cofinal chains.
\end{prop}
\begin{proof}
For either base cardinal $\nu$ every nonzero principal interval
$[0,b]$ of the annihilator is the full algebra below $b$, hence
a copy of $\U_\nu$. Such $b$ exist by taking a thin set of size
$\nu$. This proves the forward implication since Boolean operations
are determined by the bounded lattice order.

For the converse, transport the rows and discard earlier overlaps
at each stage. The unused points may be partitioned into $\theta$
sets of size $<\nu$ (allowing empty sets) and added one set to each
row. Thus every such row family has representatives forming a
partition. Any two partitions into $\theta$ sets of size $\nu$
are matched by a permutation, so their annihilators are isomorphic.

Under the last assumptions both ideals have least unbounded size
$\mu^+$ by Theorem~\ref{add} and cardinality at most $\mu^+$.
Enumerate each ideal in $\mu^+$ places. At each step bound the
current entry and all earlier choices, then increase the bound
strictly, which is possible since there is no largest member. Indeed, outside
any thin representative each row still has size $\nu$. Choose
one more point per row at $\omega$ and cofinally increasing
section sizes below $\mu$ at $\mu$. The resulting cofinal chains
both have order type $\mu^+$.
\end{proof}

\section{Refinements preserving simultaneous separation}\label{systems}

We turn from upper bounds in an ideal to upper bounds for several
families at once. In the two-sided example of Section~\ref{intro},
one wants sets covering opposite sides modulo small sets and meeting
only in a small set. More generally, we can prescribe which finite
intersections of upper bounds must be small.

\begin{defn}\label{system}
A system has a nonempty set $D$ of sides,
disjoint nonempty vertex sets $V_d$ for $d\in D$, and sets $A_v\subseteq\nu$
of size $\nu$ for $v\in V=\bigcup_{d\in D}V_d$. Write $d(v)$ for
the side of $v$. Given $W\subseteq V$ and a family $\mathcal E$ of
finite nonempty subsets of $D$, say that \emph{separation holds}
on $(W,\mathcal E)$ if there are $Z_d\subseteq\nu$, $d\in D$, with
\[
  A_v\subseteq_\nu Z_{d(v)}\quad(v\in W),\qquad
  \abs{\bigcap_{d\in e} Z_d}<\nu\quad(e\in\mathcal E).
\]
Denote this assertion by $\sep(A,W,\mathcal E)$. The same
$Z_d$ must work for all tests. Separation depends only on the classes.
For two sides and one test involving both, this is separation by
a single set and its complement. For finitely many sides, a single
test involving all of them and orthogonal generated ideals, failure
of separation is the multiple gap condition of \cite{AT}.
\end{defn}

Fix a cardinal $\lambda>0$. A \emph{refinement} assigns to every
$(v,\gamma)\in V\times\lambda$ a set $B_{v,\gamma}\subseteq A_v$
of size $\nu$, on side $d(v)$. For every $W'\subseteq V\times\lambda$ and every $\mathcal E$
we require
\begin{equation}\label{pres}
 \sep(B,W',\mathcal E)\quad\Longleftrightarrow\quad
 \sep(A,\operatorname{pr}_V W',\mathcal E).
\end{equation}
The implication from right to left follows from inclusion.
For the converse it is enough to consider one selected copy per
active vertex, since a separator for more copies works for fewer.
No lower bound is imposed on the intersections of different
members from the same side.

\begin{thm}\label{refine}
Let $\mu$ be singular. Every system on $\mu$ with $\abs V\leq\mu$
has a refinement with $\mu$ copies satisfying \eqref{pres}, with
all sets on each one side pairwise disjoint. Consequently, if
$\U_\omega\cong\U_\mu$, every system on $\omega$ with $\abs V\leq\mu$
has such a refinement with the strong Q property on each side.
\end{thm}

We next distinguish almost disjointness of the copies from the
strong Q conclusion. A $Q$-set is a subset of Cantor
space all of whose subsets are relatively $F_\sigma$. A tower here
is a strictly decreasing sequence modulo finite sets of infinite
subsets of $\omega$.

\begin{thm}\label{model}
Suppose $\mu$ is an uncountable cardinal of countable cofinality
and $2^\mu=\mu^+$. There is a ccc extension preserving cardinals
and cofinalities with all of the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathfrak p=\aleph_1$ and
$\mathfrak b=\mathfrak d=\cc=2^\mu=\mu^+$.
\item For every regular $\tau$ with $\omega<\tau<\mu$ there is a tower
of length $\tau$ without an infinite pseudointersection.
\item Every system on $\omega$ of size at most $\mu$ admits $\mu$
copies satisfying \eqref{pres} with almost disjoint sets on each
side. For any prescribed family of at most $\mu$ parameters, there
is a partition of $\omega$ into countably many parts admitting
the sections in Theorem~\ref{sections}(i). One may equally use
$\mu$ almost disjoint parts. Including all vertex sets among the
parameters makes every part preserve all separation tests. For countably many sides the refinements
can also satisfy Theorem~\ref{sections}(ii).
\item There is no uncountable $Q$-set. In particular there is no
uncountable strong Q-sequence in $\U_\omega$, and
$\U_\omega\not\cong\U_\nu$ for every $\nu>\omega$.
\item The orders $\J_{\omega,\omega}$ and $\J_{\mu,\omega}$ have
isomorphic cofinal chains of type $\mu^+$ but are not isomorphic.
\end{enumerate}
\end{thm}

\noindent\textit{Comparison with the finite ideal.}
For the comparison modulo finite sets, Chodounský
\cite[Theorem 4.5.1 and its proof]{Ch} constructs a model with
$\dd=\aleph_1$ and a strong Q-sequence of length $\omega_1$.
See also \cite[Section 3]{CDH} for the joint consistency of these
and other consequences of the classical Katowice hypothesis.
The uniform problem changes the required cardinals.
Theorem~\ref{main} forces $\dd\geq\mu^+>\aleph_1$ under the
isomorphism hypothesis. Our model attains $\dd=\mu^+$ and excludes
every uncountable strong Q-sequence. In (ii) we obtain the lengths
from Proposition~\ref{tower} alone. Its conclusion about successive
differences fails by (iv).

\subsection*{Choosing the traces before the refinement}

A \emph{trace prescription} is an array
$L=(L_{v,\gamma}:v\in V,\ \gamma<\lambda)$ with
$L_{v,\gamma}\subseteq A_v$. A refinement $B$ of a system on
$\omega$ \emph{realizes} it if there are $R_d\subseteq\omega$ with
\begin{equation}\label{realizes}
          R_{d(v)}\cap B_{v,\gamma}
                =^*L_{v,\gamma}\cap B_{v,\gamma}
                         \qquad(v\in V,\ \gamma<\lambda).
\end{equation}
One fixed refinement realizes every prescription precisely when
each side has the strong Q property. Indeed, arbitrary subsets
of the copies can serve as the $L_{v,\gamma}$.

\begin{thm}\label{count}
In the extension constructed for Theorem~\ref{model}, let a system
on $\omega$ with $\abs V\leq\mu$ and a cardinal $0<\lambda\leq\mu$
be given. Consider refinements with $\lambda$ copies satisfying
\eqref{pres} and almost disjointness on every side.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every countable list of trace prescriptions is realized by
one such refinement, with separate witnesses for each prescription.
\item If $\abs{V_d\times\lambda}\geq\aleph_1$ for some $d$, then
for every family of at most $\mu$ such refinements there is a
single prescription, using only $A_v$ and $\varnothing$, which
none of them realizes.
\end{enumerate}
The least size of a family of refinements covering all individual
prescriptions is $\mu^+$ in case (ii) and $1$ otherwise. The same
dichotomy holds if each countable list must be realized by one
member of the family.
\end{thm}

For a single vertex and $\lambda=\mu$, this already distinguishes
the order of the two choices. For the gap on the binary tree it
does so with just countably many labels per vertex, even though
all subfamilies must retain their separation behavior.

We can also determine the first length at which a prescribed list
may fail. For sets $I,J$ write $\operatorname{Rect}(I,J)$ for the
$\sigma$-algebra generated by all rectangles $A\times B$ with
$A\subseteq I$ and $B\subseteq J$. These are the abstract
rectangles of \cite[Section 2]{LMsw}. Write $I_d=V_d\times\lambda$,
the index set of the copies on side $d$.

\begin{thm}[Length of a prescribed list]\label{length}
In the extension of Theorem~\ref{model}, take a system and copies
as in Theorem~\ref{count}. For any infinite cardinal $\tau\leq\mu$
the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every list of $\tau$ trace prescriptions there is one
refinement satisfying \eqref{pres}, almost disjoint on each side,
that realizes the whole list.
\item The assertion in \textup{(i)} holds for lists using only
full and empty traces.
\item For every side $d$,
$\operatorname{Rect}(I_d,\tau)=\Pow(I_d\times\tau)$.
\item For every side $d$, either one of $\abs{I_d},\tau$ is countable
or both are at most $\aleph_1$.
\end{enumerate}
\end{thm}

Thus when every side is countable a fixed refinement works for all
lists. When the largest side has $\aleph_1$ copies, the first length
of a list that no single refinement realizes is $\aleph_2$. When
some side has at least $\aleph_2$ copies, that length is $\aleph_1$.
Here $\aleph_2<\mu$ since $\mu$ is singular of countable cofinality.
For each length $\tau$ satisfying \textup{(iv)}, the covering number
in Theorem~\ref{count} is unchanged. The same lower bound applies
to constant lists, there are at most $2^\mu$ lists of length $\tau$,
and a countable almost disjoint family has disjoint representatives.

\begin{proof}[The implications \textup{(i)}$\Rightarrow$\textup{(ii)}$\Rightarrow$\textup{(iii)}]
The first is immediate. For $E\subseteq I_d\times\tau$ prescribe
the full trace at $(i,\xi)\in E$ and the empty trace elsewhere.
Write $B_i$ for the resulting copies on this side and $R_\xi$
for their witnesses. Since all copies are infinite,
\[
 E=\{(i,\xi):B_i\subseteq^*R_\xi\}
 =\bigcup_{m<\omega}\bigcap_{n\geq m}
 \left(\{i:n\notin B_i\}\times\tau\ \cup\
                 I_d\times\{\xi:n\in R_\xi\}\right).
\]
Thus $E\in\operatorname{Rect}(I_d,\tau)$. This implication requires no
forcing hypothesis.
\end{proof}

\begin{proof}[The implication \textup{(iv)}$\Rightarrow$\textup{(iii)}]
When one factor is countable, take a countable union of rectangles.
Otherwise identify both factors with subsets of $\omega_1$.
Split a relation at the diagonal. In the half with first coordinate
at most the second, each section at a fixed second coordinate is
countable. Enumerating the sections gives a countable union of
graphs of partial functions from the second factor to the first.
Every such graph belongs to the rectangle $\sigma$-algebra.
Restrict to the domain, inject the range space into $2^\omega$,
and require equality of the codes of the first coordinate and the
function value, bit by bit. Each bit test is a union of two
rectangles. The other half follows by interchanging coordinates.
\end{proof}

We prove \textup{(iii)}$\Rightarrow$\textup{(i)} in
Lemma~\ref{longlists} and \textup{(iii)}$\Rightarrow$\textup{(iv)}
in Lemma~\ref{missingmatrix}.

\smallskip\noindent\textit{Proof strategy.}
For Theorem~\ref{refine}, we express separation by bounds on finite
intersections and choose witnesses that preserve the relevant bounds
for every choice of labels. Section~\ref{interp} strengthens the
conclusion to homomorphisms fixing parameters. Theorems~\ref{model}--\ref{length} are completed in
Sections~\ref{change} and~\ref{forcing}. There we
recover separation by changing just one coordinate of a generic
real, even when the subfamilies were chosen later.

\subsection*{A numerical criterion for separation}
For the proof of Theorem~\ref{refine}, fix $\theta=\cf\mu<\mu$
and strictly increasing infinite cardinals
$\rho_a<\mu$, $a<\theta$, cofinal in $\mu$ with
$\sum_{b<a}\rho_b<\rho_a$. Such a sequence can be chosen recursively
since fewer than $\theta$ earlier cardinals have sum below $\mu$.
Index $V$ by distinct ordinals below $\mu$.

For a family of tests $\mathcal E$ on the sides, introduce one additional vertex
$w_e$ for each $e\in\mathcal E$, carrying all of $\mu$. Use the
forbidden sets $F\cup\{w_e\}$, where $F$ selects one vertex in
$W$ from each side in $e$. We call such an $F$ a transversal of
$e$ in $W$. There are at most $\mu$ vertices in the enlarged system.
Separation is equivalent to the deletion condition of
Lemma~\ref{del} on the enlarged vertex set. Given the
$Z_d$, restrict each original set to its separator and delete
$\bigcap_{d\in e}Z_d$ from the set of $w_e$. Conversely take the
union of the remaining original sets on each side. The intersection
for $e$ lies inside the deletion at $w_e$. In particular the
numerical criterion for separation is
\begin{equation}\label{joint}
 \abs{\bigcap_{v\in F}A_v}\leq
      \max(\{\eta_e\}\cup\{\eta_v:v\in F\})
       \qquad(e\in\mathcal E,\ F\text{ a transversal of }e)
\end{equation}
for suitable infinite cardinals $\eta_e,\eta_v<\mu$. Here $\eta_e$
bounds the error for one whole test, while each $\eta_v$ can
depend on its vertex. The extra vertices allow the same separator
on a side to be used in several tests.

\begin{proof}[Proof of Theorem~\ref{refine}]
Call a finite nonempty $F\subseteq V$ admissible if no side occurs
twice. At stage $a<\theta$ consider all admissible $F$ with indices
below $\rho_a$, all assignments $s:F\to\rho_a$, and the requirement
\[
    \abs{\bigcap_{v\in F}A_v}\geq\rho_a .
\]
Whenever the requirement holds choose $\rho_a$ points
$W_{a,F,s}$ from this intersection, disjoint from all other choices
at every stage. This is possible since there are at most $\rho_a$
individual point requests at stage $a$. Process them in initial
ordinal order, so fewer than $\rho_a$ points have been used at
every choice. The choice at stage $a$ avoids all earlier stages
because $\sum_{b<a}\rho_b<\rho_a$. Define
\[
       B_{v,\gamma}=
          \bigcup\{W_{a,F,s}:v\in F,\ s(v)=\gamma\}.
\]
Singletons give size $\mu$. Admissibility and disjointness of the
witness sets give disjointness on each side.

Suppose $\sep(B,W',\mathcal E)$ holds. For each $v\in\operatorname{pr}_V W'$
choose one $\gamma_v$ with $(v,\gamma_v)\in W'$. Apply the necessary
part of \eqref{joint} to these copies, with bounds
$\eta_v,\eta_e$. Choose $a(v)$ with the index of $v$, $\gamma_v$ and
$\eta_v$ all below $\rho_{a(v)}$, and $a(e)$ with $\eta_e<\rho_{a(e)}$.
For a transversal $F$ of $e$ put
$a=\max(\{a(e)\}\cup\{a(v):v\in F\})$. If its original intersection had size
at least $\rho_a$, then $W_{a,F,s}$ for $s(v)=\gamma_v$ would
contradict the bound on the intersection of the chosen copies.
Thus \eqref{joint} holds for the original sets with bounds
$\rho_{a(v)},\rho_{a(e)}$. This gives the required separation.

For the consequence, transport the original system on $\omega$
to $\U_\mu$ and choose representatives. Apply the construction and
transport the classes back. Each resulting class is below its
original class, so a representative can be intersected with $A_v$.
Equation~\eqref{pres} and the strong Q property are preserved by
the isomorphism. No assertion about preservation of infinite joins
is needed.
\end{proof}

\section{Homomorphisms fixing prescribed parameters}\label{interp}

A stronger version of the construction preserves equations among
the separating elements. All homomorphisms in this section preserve
the unit. For a Boolean algebra $B$ and $0<p\in B$, let $B\rest p$
be the algebra below $p$, with unit $p$, and let $\pi_p(x)=x\wedge p$.
A section is a homomorphism $s:B\rest p\to B$ with
$\pi_p s=\operatorname{id}$. For a set $T$ of size $\mu$ write
$\U(T)=\Pow(T)/[T]^{<\mu}$.

\begin{lem}[Interpolation]\label{interpolate}
Let $\mu$ be singular with $\theta=\cf\mu$ and let $\abs T=\mu$.
Use a strictly increasing \emph{continuous} sequence of infinite
cardinals $(\sigma_a:a<\theta)$ cofinal in $\mu$ with
$\sigma_0\geq\theta$. Suppose we have at most $\mu$ pairs
$(A_i,C_i)$ of subsets of $\mu$ and $T$, respectively.
Assign a rank $r_i<\theta$ to each pair, with at most $\sigma_a$
indices of rank below $a$. Suppose for every $a<\theta$ and
finite $F\subseteq\{i:r_i<a\}$ we have
\begin{equation}\label{implication}
 \abs{\bigcap_{i\in F} A_i}\geq\sigma_a
      \quad\Longrightarrow\quad
 \abs{\bigcap_{i\in F} C_i}\geq\sigma_a .
\end{equation}
Then there is a homomorphism $h:\U(T)\to\U_\mu$ satisfying
$[A_i]\leq h([C_i])$ for every $i$.
\end{lem}
\begin{proof}
Let $E_a$ be the union of the initial segment $\sigma_a$ of $\mu$
and all intersections on the left of \eqref{implication} of
size $<\sigma_a$ from the indicated finite families. Its size is at
most $\sigma_a$. There are at most $\sigma_a$ finite index sets in this union,
each contributing fewer than $\sigma_a$ points. The $E_a$ increase
continuously. Indeed, at a
limit stage any relevant finite set of ranks occurs earlier, and
any size strictly below $\sigma_a$ is strictly below some earlier
$\sigma_b$.

For $x\notin E_0$ the first stage containing $x$ is therefore a
successor $a(x)+1$. We have $x\notin E_{a(x)}$ and for each
$b<\theta$ fewer than $\mu$ points satisfy $a(x)<b$, as these
points belong to $E_b$. Choose an ultrafilter $u_x$ on $T$ containing
\[
  \{C_i:r_i<a(x),\ x\in A_i\}
  \quad\text{and the complements of all sets of size }<\sigma_{a(x)}.
\]
Every finite intersection of the first family has size at least
$\sigma_{a(x)}$ by the choice of $E_{a(x)}$ and \eqref{implication}.
This gives the finite intersection property. For $x\in E_0$ take
arbitrary ultrafilters. Define
\[
             h([C])=[\,\{x<\mu:C\in u_x\}\,].
\]
The map on representatives respects Boolean operations. If
$\abs C<\mu$, choose $b$ with $\abs C<\sigma_b$. Only points of
$E_b$ can contribute to the displayed set. Hence the map descends
to the quotient. For each $i$, all $x\in A_i$ outside $E_{r_i+1}$
satisfy $C_i\in u_x$. This proves the claimed inequalities.
\end{proof}

\begin{thm}\label{sections}
Let $\mu$ be singular and $\mathcal A\subseteq\U_\mu$ have size
at most $\mu$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a partition $(P_\gamma:\gamma<\mu)$ of $\mu$ into
sets of size $\mu$ such that, for $p=[P_\gamma]$, the map $\pi_p$
has a section $s_p$ with
\[
               s_p(a\wedge p)=a\qquad(a\in\mathcal A).
\]
\item The refinement in Theorem~\ref{refine} can be chosen so that
for every $W'\subseteq V\times\mu$ and every family of upper bounds
$z_d\in\U_\mu$ with $[B_{v,\gamma}]\leq z_{d(v)}$ for
$(v,\gamma)\in W'$, there is an endomorphism $h$ of $\U_\mu$
fixing $\mathcal A$ pointwise and satisfying
\[
       [A_v]\leq h(z_{d(v)})\qquad(v\in\operatorname{pr}_V W').
\]
\end{enumerate}
Both statements transfer under $\U_\omega\cong\U_\mu$, with
strong Q families in place of disjoint representatives. In (i)
one can also take a partition of $\omega$ into countably many parts.
\end{thm}
\begin{proof}
Choose representatives of the parameters and let $\mathcal C$ be
the Boolean algebra of actual sets they generate, of size at most
$\mu$. Index it by distinct ordinals below $\mu$. Use the continuous
sequence of Lemma~\ref{interpolate}. For (i), at stage $0$ and at
every successor stage $a$, choose $\sigma_a$ fresh points of $C$
for every $C\in\mathcal C$ of index below $\sigma_a$ and size at
least $\sigma_a$, for each $\gamma<\sigma_a$. Include all finite intersections
of the eligible factors whenever the intersection itself has
size at least $\sigma_a$. Include the empty intersection as well. Allocate the points to $P_\gamma$. At a successor $a=b+1$ at most
$\theta\cdot\sigma_b=\sigma_b<\sigma_a$ points have been used
at earlier stages. The recursion within
a stage is as in Theorem~\ref{refine}. Allocate the unused points
arbitrarily. For all $a$, including limits, we have
\[
  \gamma,\operatorname{index}(C)<\sigma_a,\quad
  \abs C\geq\sigma_a\quad\Longrightarrow\quad
                      \abs{P_\gamma\cap C}\geq\sigma_a .
\]
At limits this follows by cofinality from earlier successors.
This assertion applies to a finite intersection as soon as its
factors are indexed below $\sigma_a$, even if the intersection's
own index comes later. This is why the construction includes
separate requests for finite intersections.

Fix $\gamma$. Apply the lemma to $(C,C\cap P_\gamma)$ for
$C\in\mathcal C$, assigning each pair a rank $r$ with
$\gamma,\operatorname{index}(C)<\sigma_r$. We obtain $h$ carrying
each parameter trace to the original parameter, since complements
are included as well. With $\U(P_\gamma)$ identified with the
relative algebra, the map
\[
                  s_p(x)=x\vee\bigl(h(x)\wedge\neg p\bigr)
\]
is the required section.

For (ii), repeat the construction of Theorem~\ref{refine} at stage
$0$ and the successor stages, using $\sigma_a$. Include requests
inside
\[
                   C\cap\bigcap_{v\in F} A_v
\]
for every admissible $F$ and label assignment available at that
stage and each finite intersection $C$ of available parameter
sets, including $\mu$. As before require the intersection to have
size at least $\sigma_a$. Write the resulting sets as $B_{v,\gamma}$ by taking the union
of the witness sets with label $\gamma$ at $v$ as in
Theorem~\ref{refine}. Each stage still has at most $\sigma_a$ point
requests. The indices of the vertices and of all parameter factors,
and the finitely many labels, are below $\sigma_a$. When $a$ is
a limit they lie together below some $\sigma_b$ with $b<a$. The
original intersection, if of size at least $\sigma_a$, qualifies
at every subsequent successor stage below $a$. Taking the supremum
of the resulting lower bounds yields $\sigma_a$. Allowing $F=\varnothing$ needs no requests, since in
that case both sides of \eqref{implication} will be identical.

Fix the upper bounds with representatives $Z_d$, and choose one
active label $\gamma_v$ per active vertex. Use the pairs
$(C,C)$ for $C\in\mathcal C$ and $(A_v,Z_{d(v)})$ for active vertices.
Choose ranks so that indices, chosen labels and the sizes of
$B_{v,\gamma_v}\setminus Z_{d(v)}$ are below the corresponding
$\sigma_r$. To check \eqref{implication}, retain just one vertex
per side in a finite test. This can only enlarge the left intersection
and leaves the right one unchanged. The retained vertices are
admissible, so their witnesses in the parameter intersection give
at least $\sigma_a$ points. Deleting the finitely many error sets,
each of size $<\sigma_a$, leaves $\sigma_a$ points on the right.
The lemma gives the inequalities in (ii). Since $\mathcal C$
contains complements, $h$ fixes each of its classes. To see
\eqref{pres} directly, take the $z_d$ to be separators of the
chosen copies. Applying $h$ preserves every prescribed zero
intersection and yields separators of the original sets.

All assertions about the homomorphisms are invariant under Boolean
isomorphisms. For the countable partition conclusion on $\omega$,
first make countably many transferred representatives disjoint by
finite deletions. If $p\leq q$ and $p$ has the required section,
then $x\mapsto x\vee(s_p(x\wedge p)\wedge\neg q)$ works for $q$.
Indeed this formula is the identity below $q$ after restriction,
and off $q$ the equations for the parameters follow from the
corresponding equations for $s_p$. Thus leftover points may be
put in the first part.
\end{proof}

In particular every system of Boolean equations with parameters
in $\mathcal A$ is solvable in the full algebra if and only if it
is solvable after restriction to one specified part. Apply $\pi_p$
in one direction and $s_p$ in the other. Any chosen solution in
the relative algebra lifts to a solution extending it. This last
assertion also preserves any inequations true of that solution,
since $s_p$ is injective.

\begin{cor}[Restriction to a single part]\label{split}
For every system as in Theorem~\ref{refine} on $\mu$, there is a
partition $(P_\gamma:\gamma<\mu)$ of $\mu$ such that restricting
all members to \emph{any} $P_\gamma$ preserves their positivity
and all tests $\sep(A,W,\mathcal E)$. Under $\U_\omega\cong\U_\mu$, the
corresponding conclusion holds on $\omega$ with a partition into
countably many parts. One can also use $\mu$ almost disjoint parts
on $\omega$ forming a strong Q-sequence.
\end{cor}
\begin{proof}
Use Theorem~\ref{sections}(i) with all the vertex classes as
parameters. For a part $p$, the equation $s_p([A_v]\wedge p)=[A_v]$
gives positivity. For a separator of the restrictions, meet each
of its entries with $p$ and apply $s_p$. This gives the required
upper bounds and preserves all zero intersections. The other
direction follows from inclusion. The transferred versions follow
from the same argument.

One can also obtain the original partition on $\mu$ directly,
without ultrafilters. In the proof of Theorem~\ref{refine} use only
constant label assignments $s(v)=\gamma$. Put each witness set in
$P_\gamma$ for its label and distribute unused points arbitrarily.
The singleton requests give positivity, and the same intersection
bounds prove preservation for each fixed label.
\end{proof}

\section{Two colorings of the binary tree}\label{meet}

For $x\ne y$ in $2^\omega$ write $x\wedge y$ for their longest
common initial segment. Let $T=2^{<\omega}$. The following
application uses the elementary binary prediction argument in
\cite[Lemma 1]{St}. It is useful to distinguish the size of the
domain from the continuity of the coloring. The domain need not
contain a perfect subset.

\begin{cor}\label{colors}
Suppose $\U_\omega\cong\U_\mu$ for an uncountable $\mu$. For every
$X\subseteq 2^\omega$ with $\abs X\leq\mu$ there is $c:T\to\omega$
such that for every uncountable $Y\subseteq X$ and every $k<\omega$,
\[
   \{\lh(x\wedge y):x,y\in Y,\ x\ne y,\ c(x\wedge y)=k\}
                \quad\text{is unbounded in }\omega .
\]
In particular the continuous pair coloring $\{x,y\}\mapsto c(x\wedge y)$
takes every value on every uncountable subset of $X$.
\end{cor}
\begin{proof}
By Theorem~\ref{main}, $\cf\mu=\omega$. If $X$ is countable
any coloring works. Suppose $X$ is uncountable.

Discard the countably many eventually constant branches and put
\[
  A_{x,d}=\{x\rest n:n<\omega,\ x(n)=d\}\qquad(d=0,1).
\]
For uncountable $Y$ the two sides restricted to $Y$ cannot be
separated modulo finite sets. A separator would predict the next
bit correctly at every sufficiently long prefix of each branch
in $Y$. A fixed predictor succeeds eventually on at most countably
many branches, since each initial segment from which it succeeds
determines the rest of the branch.

The two sides together have at most $\mu$ vertices. Take
a partition from Corollary~\ref{split} and let $c$ record its
part numbers. If $Y$ had no meet of color $k$ above a fixed length,
all sufficiently long nodes of color $k$ would have at most one
successor used by $Y$. Predicting that successor would separate the
two sides on part $k$, using the set of nodes predicted to have
successor $0$. This contradicts preservation of the subgap on $Y$. Continuity follows from
local constancy of the meet on distinct pairs.
\end{proof}

The proof uses only the countable partition conclusion of
Theorem~\ref{model}(iii) once the system has been specified.
Thus the coloring exists in that model for every such $X$.

\subsection*{Prescribed limits on the two sides}

The coloring in Corollary~\ref{colors} survives in our extension.
A second coloring on the same tree detects a property lost in
that extension. Fix an uncountable $X\subseteq 2^\omega$ all of
whose branches have infinitely many zeros and ones. Suppose
\[
  B_{x,d,j}\subseteq A_{x,d}\qquad
          (x\in X,\ d\in\{0,1\},\ j<\omega)
\]
is a refinement with countably many copies satisfying \eqref{pres}.
For a function on $T$, convergence along an infinite $B\subseteq T$
means convergence outside finite subsets of $B$.

\begin{thm}\label{osc}
For this fixed refinement the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On each side separately, every subfamily of the indexed
copies can be separated from its complement. That is, one subset
of $T$ almost contains every chosen copy and meets every other
copy on that side in a finite set.
\item For every assignment of reals $r_{x,d,j}\in 2^\omega$ such
that $\{r_{x,d,j}:j<\omega\}$ is dense for each $x,d$, there are
maps $h_0,h_1:T\to 2^\omega$ such that
\[
                h_d(t)\longrightarrow r_{x,d,j}
                \quad\text{along } B_{x,d,j}
                         \quad(x\in X,\ d<2,\ j<\omega).
\]
Moreover, outside a single countable subset of $X$, for both
$d<2$ and every $j$, the map $h_{1-d}$ visits every nonempty
basic open set infinitely often along $B_{x,d,j}$.
\end{enumerate}
\end{thm}
\begin{proof}
Assume (i). For each side and each bit, separate the copies
assigned a one at that bit from the copies assigned a zero.
Use the indicator functions of the separators as the bits of
$h_d$. Every finite prefix then stabilizes on each specified copy.

Fix $d$ and a nonempty basic clopen set $U$. If uncountably many
$x$ have some $j_x$ for which $h_{1-d}^{-1}[U]$ meets $B_{x,d,j_x}$
only finitely, choose for each such $x$ a $k_x$ with
$r_{x,1-d,k_x}\in U$. Convergence implies that $h_{1-d}^{-1}[U]$
almost contains $B_{x,1-d,k_x}$. This separates the chosen copies,
contrary to \eqref{pres} and the binary prediction argument in
Corollary~\ref{colors}. Taking the union over the countable basis
and the two choices of $d$ proves (ii).

Conversely, fix a side and a subfamily. Split the labels into two
infinite sets $J_0,J_1$. First apply (ii) with the labels in $J_i$
dense in the cylinder of first bit $i$, using these assignments
at every vertex. The first output bit separates the two blocks
of copies. For each $i$, apply (ii) again, prescribing on $J_i$
the first bit indicating membership in the subfamily and using
the other block for a dense list of reals. On the region assigned
to $J_i$ by the first application, use the bit from this last
application for $i$. The resulting set realizes the desired
separation. Only convergence was needed in this direction.
\end{proof}

If $\U_\omega\cong\U_\mu$ and $\abs X\leq\mu$, a single refinement
works for every assignment in (ii). Indeed, keep countably many
labels from Theorem~\ref{refine} and use full and empty traces.
In the model of Theorem~\ref{model}, no refinement of this system
satisfies (i). Fix just one label on one side. Its copies are
distinct infinite sets, and (i) would make every subfamily
relatively $F_\sigma$ by the almost inclusion test. This would
give an uncountable $Q$-set. Thus even for this one gap, preserving
all separation tests leaves a further requirement on the copies.

\section{Changing a Cohen coordinate}\label{change}

The proof of Theorem~\ref{model}(iii) has to handle subfamilies
and separators added \emph{after} we have chosen the pieces.
We choose them with a Cohen real. A change at one late coordinate
can put a point into several prescribed pieces simultaneously.
The following lemma ensures that the conditions deciding the
relevant witnesses survive all sufficiently late changes.

We use finite support iterations of the following forcings. A Cohen
coordinate adds a point of $\prod_{n<\omega}H_n$ by finite initial
segments, where each $H_n$ is a fixed nonempty finite set. Hechler
forcing $\DD$ in the current model consists of $(s,h)$ with
$s\in\omega^{<\omega}$ and $h\in\omega^\omega$. The order extends
the stem $s$, increases $h$ pointwise and requires every new stem
entry at $n$ to be at least $h(n)$. In particular $\DD$ is
$\sigma$-centered and its generic real eventually dominates every
function of the current model. All iterations below use the full
Hechler forcing of the intermediate model.

We give the preservation argument explicitly. A change at one late
coordinate of a real may affect infinitely many values of a name for
a function. The pointwise supremum in the next lemma controls the
effect on later Hechler coordinates.

\begin{lem}[Convergence through an iteration]\label{convergence}
Let $G$ be generic for a forcing $\PP$ over $V$ and let
$(H_k:k<\omega)$ be a fixed sequence of nonempty finite sets.
Suppose the entire array $(G_{k,u}:k<\omega,\ u\in H_k)$ belongs
to $V[G]$ and consists of $\PP$-generics over $V$ with
$V[G_{k,u}]=V[G]$, such that
\begin{equation}\label{conv}
   p\in G\ \Longrightarrow\
     (\exists m)(\forall k\geq m)(\forall u\in H_k)\ p\in G_{k,u}.
\end{equation}
Continue by a finite support iteration of Cohen and Hechler
forcings as above, with length, types of iterands and finite
alphabets fixed in the ground model. Use the same coordinate filters at every later
stage for all generics. This gives generic extensions with the same
universe, and \eqref{conv} holds for the full iteration.
\end{lem}
\begin{proof}
All changed generics give the same base extension. The tail iteration
is the same forcing there, by its fixed definition, so we can use
exactly the same tail generic. This observation applies to every
initial segment. In particular the entire array of changed prefix
generics belongs to the actual prefix extension. Equivalently one
can factor each iteration at the original forcing $\PP$.

Prove \eqref{conv} by induction. It implies that the values of any
name for a natural number eventually agree uniformly over $u$, by
choosing a condition deciding its value in the original generic.
The same is true of names for finite strings. At a Cohen successor
step this suffices. At a limit step every condition has bounded
support by finite support.

At a Hechler step let a condition in the generic have value $(s,h)$
there, with changed evaluations $(s_{k,u},h_{k,u})$. Its prefix
belongs to all sufficiently late changed generics by induction.
The names may be made total by using a default value off the prefix
condition. Then $s_{k,u}=s$ eventually, and for each $n$ we have
$h_{k,u}(n)=h(n)$ eventually, uniformly over $u\in H_k$. Thus
\[
       h^*(n)=\max\bigl(\{h(n)\}\cup
              \{h_{k,u}(n):k<\omega,\ u\in H_k\}\bigr)
\]
is finite for each $n$. For each $n$ only finitely many $k$ can contribute a value
different from $h(n)$ and each $H_k$ is finite. The array
hypothesis puts $h^*$ in the prefix extension, before the next
Hechler real is added.
The actual Hechler real $d$ eventually dominates $h^*$. For the
remaining finitely many $n\geq\lh(s)$ use eventual agreement of the
bounds and $d(n)\geq h(n)$.

For clarity, a condition $(t,g)$ belongs to the Hechler generic
exactly when $t$ is an initial segment of $d$ and $d(n)\geq g(n)$
for every $n\geq\lh(t)$. These requirements are necessary and imply
compatibility with every condition in the generic. The dense set
of extensions of, or conditions incompatible with, $(t,g)$ gives
membership. The preceding estimates therefore prove the successor
step.
\end{proof}

At a Cohen coordinate, replacing its $k$th value by $u\in H_k$
satisfies the hypotheses of Lemma~\ref{convergence}. A finite change
preserves genericity and the generated model. Conditions use finite
stems, so \eqref{conv} holds at that stage even if the earlier
forcing was arbitrary.

\begin{prop}[Refinement in the final model]\label{cohen}
Suppose a system on $\omega$, representatives of a family of
parameters in $\U_\omega$, a nonzero cardinal $\lambda$ and distinct
binary reals $r_{v,\gamma}$, $v\in V$, $\gamma<\lambda$,
are present before a fresh Cohen coordinate. Suppose also that the
sides have distinct real codes there. Follow this coordinate by any
iteration as in Lemma~\ref{convergence}. In the final model the
system has a refinement with $\lambda$ copies satisfying \eqref{pres}
and almost disjointness on each side. For any given countable list of trace prescriptions present
before the fresh coordinate, the refinement can be chosen to realize
the whole list. There is also a partition of $\omega$ into
countably many parts as in Theorem~\ref{sections}(i), as well as a
family of $\lambda$ almost disjoint parts with the same section
property. For countably many sides the refinement satisfies Theorem~\ref{sections}(ii) as
well. Subfamilies, tests and upper bounds may be new in the final
model.
\end{prop}
\begin{proof}
Regard the earlier quotient as embedded in the final quotient
by sending each old representative to its class in the extension.
Finite error between old sets is absolute. Fix distinct real codes
$q_d\in 2^\omega$ for the sides. Use a Cohen
coordinate with finite alphabets
\[
        H_n=(2^n)^{2^n}\times\{0,\ldots,n\},
       \qquad (s_n,j_n)\in H_n .
\]
An ordinary binary Cohen coordinate suffices. Group finitely many
bits at a time into disjoint consecutive blocks and use a surjection
onto $H_n$. For each replacement choose a preimage block by a
fixed rule, leaving the actual block unchanged when the symbol
already has the desired value. Changing a single late block
preserves the model and satisfies \eqref{conv}.

Let $(L^m:m<\omega)$ be the given list, padding with empty
prescriptions if needed. For each pair $(v,\gamma)$ and $n<\omega$
define a target $w_{v,\gamma,n}\in 2^n$ by
\[
  w_{v,\gamma,n}(2m)=r_{v,\gamma}(m),\qquad
  w_{v,\gamma,n}(2m+1)=\mathbf 1_{L^m_{v,\gamma}}(n)
\]
whenever the indicated coordinate is below $n$. Put
\[
 B_{v,\gamma}=\{n\in A_v:
         s_n(q_{d(v)}\rest n)=w_{v,\gamma,n}\},
       \qquad P_j=\{n:j_n=j\}.
\]
If two identifiers differ at bit $m$, the corresponding targets
differ at bit $2m$ for every $n>2m$. Thus the copies are almost
disjoint on that side. Every copy is infinite by density, since at
each unused $n\in A_v$ one can prescribe its entire target.
The sets $A_v\cap P_j$ are infinite by the same reasoning.
The odd bits give the witnesses
\[
       R_{d,m}=\{n>2m+1:s_n(q_d\rest n)(2m+1)=1\}.
\]
For each $m$ the equality in \eqref{realizes} holds on every
copy at all $n>2m+1$, even with a common cutoff. The targets
may change with $n$. All were specified before this coordinate.

Work in the final extension. Suppose the selected copies $W'$ have
separators $Z_d$ for all edges $e$ of a family $\mathcal E$ of
finite nonempty sets of sides. Choose just one label $\gamma_v$
per active vertex $v$ and write $W$ for the active original vertices.
Take integers $m_v$ above which $B_{v,\gamma_v}\subseteq Z_{d(v)}$
and integers $m_e$ above which $\bigcap_{d\in e}Z_d$ is empty.
Here and below inclusions above an integer concern the points at
least that integer.

Use names for all these objects and one condition in the generic
forcing the assertions just made. Here we may factor at the stage
just before the fresh Cohen coordinate. In that ground model all
vertices, labels and finite tests are available individually, even
if the sets of active vertices and tests are new. For each active vertex choose a
condition in the generic deciding its membership in $W$, its label
and its bound. For each $e\in\mathcal E$ choose one deciding its
membership and its bound. By Lemma~\ref{convergence} choose
$l_v\geq m_v$ and $l_e\geq m_e$ large enough that these decisions
and the common assertion hold after \emph{every} change at a single
$n$ above the respective cutoffs. Increase $l_e$ until all sides
in $e$ have different prefixes of length $l_e$. The original sets
and the real codes are unchanged.

If a transversal $F$ of $e$ in $W$ had a common point
$n\geq\max(\{l_e\}\cup\{l_v:v\in F\})$ of the original sets, change
the Cohen symbol at $n$ so that
$s_n(q_{d(v)}\rest n)=w_{v,\gamma_v,n}$ for every $v\in F$.
In the changed generic the point $n$ would belong to all its
separators for $e$, a contradiction. Taking
$\bigcup_{v\in W\cap V_d}(A_v\setminus l_v)$ on side $d$ thus
witnesses simultaneous separation in the actual extension, with
intersection on edge $e$ contained in $l_e$. This argument uses the changed values of the names for the
separators. Only the finitely many stated decisions and the general
assertion about the separators must survive a given change.

For the stronger assertions we record a consequence of convergence.
Choose in the final model one change $u_n\in H_n$ at each $n$,
allowing no change. For a name $\dot X$ for a subset of $\omega$
define
\begin{equation}\label{diagmap}
       h([\dot X^G])=
        [\,\{n:n\in \dot X^{G_{n,u_n}}\}\,].
\end{equation}
This prescription defines a unital endomorphism. Use a ground model
set of nice names, with their evaluations in all these generics.
Their evaluations define a set of input and output pairs in the
final extension, since the changed generics form an array there.
When two such names agree modulo finite in $G$, one condition in
$G$ forces agreement above a fixed integer. By \eqref{conv} the
diagonal evaluations agree eventually. The same argument for
each Boolean operation proves the assertion. Names from before
the fresh coordinate have fixed values, so all old parameters are
fixed.

For $P_j$ select a symbol with second component $j$ for each
$n\geq j$, making no change if it already has this component.
Then $h([P_j])=1$ and $h(x)\wedge[P_j]=x\wedge[P_j]$ for every
$x$. Restricting $h$ to the relative algebra gives a unital section.
For each old parameter $a$ we have
$h(a\wedge[P_j])=h(a)\wedge h([P_j])=a$. For the almost disjoint version use $\lambda$ distinct
old codes $t_\gamma\in 2^\omega$ and parts
$\{n:s_n(0^n)=t_\gamma\rest n\}$. Each is infinite by density.
For each fixed part use the same argument, changing a symbol only
if its value at $0^n$ needs correction.

For countably many sides and any given upper bounds,
use the vertex decisions above without any edge tests. At each
$n$ use a finite initial list of sides with distinct prefixes of
length $n$, chosen so every fixed side belongs to the list
eventually. For example take the longest such initial list among
the first $n$ sides. For each listed side with a vertex $v\in W$
such that $n\in A_v$ and $n\geq l_v$, choose one such $v$ and
prescribe $w_{v,\gamma_v,n}$ for this side in the changed symbol. The new value of $Z_d$
contains $n$ for every side with such a choice. Consequently
$[A_v]\leq h([Z_{d(v)}])$ for each active $v$, proving the last
assertion.
\end{proof}

\subsection*{From rectangles to arbitrary traces}

\begin{lem}\label{longlists}
Follow a ccc forcing by $\mu^+$ successive pairs of binary Cohen
and full Hechler coordinates with finite support. Suppose in the
final model that $\bb=\mu^+$ and that every sequence of at most
$\mu$ reals occurs at a bounded stage. For a list $(L^\xi:\xi<\tau)$ as in
Theorem~\ref{length}, suppose that for each $d$ and $n<\omega$,
\[
       E_{d,n}=\{(i,\xi)\in I_d\times\tau:n\in L_i^\xi\}
                         \in\operatorname{Rect}(I_d,\tau).
\]
Then one refinement as in Theorem~\ref{length}\textup{(i)}
realizes the list.
\end{lem}
\begin{proof}
Work first in the final model. Each $E_{d,n}$ belongs to the
$\sigma$-algebra generated by countably many rectangles, since
the union of all such countably generated subalgebras is itself a
$\sigma$-algebra. For fixed $d$ collect their first factors for all
$n$. Encode membership in these countably many sets in a real
$r_i$ for $i\in I_d$. Include an extra identifier so that the
$r_i$ are distinct over all sides, using $\abs{V\times\lambda}\leq\mu<\cc$.
For each fixed $d,\xi,n$, the set
\[
           \{r_i:i\in I_d,\ n\in L_i^\xi\}
\]
is Borel relative to $X_d=\{r_i:i\in I_d\}$. Indeed taking the
section at $\xi$ commutes with complements and countable unions,
and the generating sections are relatively clopen.

Every relative Borel set in a subspace $X$ of $2^\omega$ of size
below $\bb$ is relatively $F_\sigma$. To see this, write a relative
$G_\delta$ set as $X\cap\bigcap_m U_m$ with $U_m$ decreasing open
sets. Write $U_m=\bigcup_k C_{m,k}$ with the $C_{m,k}$ clopen and
increasing in $k$. For each point of the intersection in $X$, take
the function assigning to $m$ the first successful $k$. One function
$g$ eventually dominates them all. The original set equals
\[
         X\cap\bigcup_{a<\omega}\bigcap_{m\geq a} C_{m,g(m)}
\]
by monotonicity of the $U_m$. Hence the relatively $F_\sigma$ sets
are closed under complements as well as countable unions.

For fixed $d,\xi,n$ write the positive and negative sections in
$X_d$ as intersections with countable unions of closed sets.
Interleave the two lists of closed sets, labelling each term by
its bit. On a finite string $s$, let $u_{d,\xi,n}(s)$ be the bit of
the first term meeting the cylinder of $s$, with default zero.
For $i\in I_d$ the values on the prefixes of $r_i$ eventually equal
$\mathbf 1_{L_i^\xi}(n)$. Indeed the first closed set containing
$r_i$ has the correct bit, and a long enough prefix excludes all
earlier terms.

For each $i,\xi$ take the function of $n$ giving a sufficient prefix
length for this stabilization. There are at most $\mu$ such
functions. Use $\bb>\mu$ again to choose a strictly increasing
$k:\omega\to\omega$, $k(n)\geq n$, eventually dominating them all.
Thus for each $i\in I_d$ and $\xi<\tau$,
\[
 u_{d,\xi,n}(r_i\rest k(n))=\mathbf 1_{L_i^\xi}(n)
                 \quad\text{for all sufficiently large }n.
\]
Reindex the system by ordinals. All data needed now, including $k$,
the codes $r_i$, distinct side codes $q_d$, the list and the maps
$u_{d,\xi,n}$ on finite strings, can be coded by at most $\mu$ reals.
Choose a later Cohen coordinate.

Use the symbols of Proposition~\ref{cohen} at positions $k(n)$,
putting, for $i=(v,\gamma)\in I_d$,
\[
 \begin{split}
 B_i&=\{n\in A_v:s_{k(n)}(q_d\rest k(n))=r_i\rest k(n)\},\\
 R_{d,\xi}&=\{n:u_{d,\xi,n}(s_{k(n)}(q_d\rest k(n)))=1\}.
 \end{split}
\]
The stabilization gives \eqref{realizes}. Each copy is infinite by
density and distinct codes give almost disjointness on one side.
The separator argument of Proposition~\ref{cohen} applies unchanged
apart from replacing the symbol at $n$ by the symbol at $k(n)$.
More explicitly, a cutoff for a decision is still sufficient since
$k(n)\geq n$. For the finitely many distinct sides of a test,
their prefixes of length $k(n)$ are eventually distinct. One change
of the symbol can therefore impose the target prefix of each
selected copy on these sides. The strict increase of $k$ ensures
different points use different positions. This gives \eqref{pres}
even for subfamilies added later.
\end{proof}

\section{Towers and the separating model}\label{forcing}

We prepare the towers before the iteration. The finite condition
forcing is the decreasing version of the classical tower forcing,
as described for one chain in \cite[Example 30]{BC}. Let $L$ be a
disjoint union of well-ordered chains. A condition of $\HH(L)$ is
a triple $(F,m,t)$ where $F\subseteq L$ is finite, $m<\omega$ and
$t:F\times m\to 2$. Extensions enlarge $F$ and $m$, agree on the
old rectangle, and on new levels are nonincreasing along comparable
members of the old $F$. Thus a longer condition $(F',m',t')$
must satisfy
\[
  t'(\alpha,n)\geq t'(\beta,n)
    \quad(\alpha<_{L}\beta\text{ in }F,\ m\leq n<m').
\]
The forcing is ccc. Thin an uncountable family to a common length,
a $\Delta$-system of domains and a common assignment on the root.
Two such conditions have their union as a common extension. Let
$T_\alpha$ be the set of levels with generic value $1$ at $\alpha$.
Each $T_\alpha$ is infinite and $T_\beta\subsetneq^*T_\alpha$ for
$\alpha<_{L}\beta$, where strictness is modulo finite sets. Indeed
one can put both indices in the domain and choose arbitrarily high
new levels with a drop between them.

\begin{lem}[Restriction to a suborder]\label{submodel}
Follow $\HH(L)$ by a fixed finite support iteration of full Hechler
and Cohen forcings. For every ground model $A\subseteq L$ the corresponding iteration
starting with $\HH(A)$ embeds completely by restriction of the
base generic and the use of the same subsequent generic reals.
Every real in the full extension belongs to such a subextension
for some countable $A$ in the ground model.
\end{lem}
\begin{proof}
At the base, restriction of a condition to $A$ is a reduction. Any
extension of its restriction can be combined with the original
condition by filling missing old indices on the new levels,
interpolating the nonincreasing values along each finite chain.
More explicitly, on each new level the values already assigned on
$F\cap A$ form a nonincreasing sequence. Put ones through its last
one and zeros afterwards on $F$, using all zeros if there are no
ones. The original rectangle covers all older levels on $F$.
This gives a common extension. Restricting a common extension
also shows that base incompatibility is unchanged.

At a successor step the smaller Hechler forcing is a complete
suborder of the larger one. To see this, take a maximal antichain
in the smaller model. It is countable. For fixed stem $s$ the
existence of a bound $h$ making $(s,h)$ incompatible with all its
members is the existence of a branch through a tree on $\omega$
in the smaller model. Indeed compatibility with each given member
is decided by comparing stems and finitely many values of the
bounds. Thus the set of possible $h$ incompatible with every member
is closed, with a tree code in the smaller model. If the set is
empty there, an ordinal rank witnesses well-foundedness of the
tree in the larger model as well. The antichain remains maximal. Compatibility itself is absolute. For Cohen forcing
this is immediate. The generic filter in the smaller model is read
from the same real, by the membership criterion in
Lemma~\ref{convergence} in the Hechler case. These facts give the
two-step complete embedding by factoring at the previous stage.
At a limit, reduce a condition at a stage bounding its finite
support. A stronger condition of the smaller iteration can be
amalgamated first below that stage and then by retaining its tail.
This proves completeness throughout.

For the last assertion work with the dense presentation using names
for stems and real bounds read from countable deciding antichains
in earlier stages. This presentation is available by ccc and the
usual replacement of a name for a real by a nice name. For a condition, start with its finite support and include the
conditions in every deciding antichain for its coordinate names.
Continue recursively for those conditions, moving to earlier
stages. There are countably many nodes at each finite depth.
The union of their finite base domains is countable. Induction
on stages now places the condition in the presentation over these
base indices. A name for a real uses
countably many such conditions. Their base supports are contained
in one countable $A$. All deciding antichains used by the name
remain maximal in the restricted forcing by compatibility and
completeness. This also explains why the name can be read using
only the restriction to $A$ and the later generic reals.
\end{proof}

\begin{lem}\label{towers}
In the extension of Lemma~\ref{submodel}, every component of $L$
of uncountable cofinality gives a tower with no infinite
pseudointersection.
\end{lem}
\begin{proof}
Let $R\subseteq\omega$ be infinite and choose $A$ as in
Lemma~\ref{submodel}. Take $\beta$ in the specified component
strictly above all its members in $A$. Work in the intermediate
extension using $A\cup\{\beta\}$ and the full tail of the iteration.
The real $R$ is still present, with its reading from the smaller
extension. The index $\beta$ is now maximal in its component. Passing to
this intermediate extension is essential, since lowering a bit at
an interior index could violate the inequality with a larger one.

For each $k$ replace the value at $(\beta,k)$ by zero, leaving all
other base values unchanged. This gives another base generic with
the same extension. In fact, below a condition with $\beta$ in its
domain and length greater than $k$, changing that single old bit
is an isomorphism of cones. The two arrays determine each other using at most a single bit
of ground model information. All modified arrays are obtained
by the same definable rule in the base extension.

These changes satisfy \eqref{conv}. A condition belongs to the base
generic exactly when its finite rectangle agrees with the array
and the array is nonincreasing on its finite domain above the
specified length. For sufficiency, any two such conditions are
compatible by using the array on their union up to the longer
length, and the generic meets the dense set deciding membership.
For $k$ beyond the length of a condition, decreasing the bit at
the maximal index cannot invalidate these inequalities.

Apply Lemma~\ref{convergence}. The restriction to $A$ and all
subsequent coordinate reals are fixed, so the smaller-model reading
of $R$ is unchanged. If $R\subseteq^*T_\beta$, a condition in the
generic would force this with some fixed finite threshold. Take
$k\in R$ beyond that threshold and large enough for \eqref{conv}.
The changed generic contradicts the forced inclusion. Thus
$R\setminus T_\beta$ is infinite, a statement about two reals
absolute to the full extension.
\end{proof}

\begin{lem}[One omitted trace]\label{omitted}
Let $\mu$ be uncountable. Follow a ccc forcing by $\mu^+$ successive
pairs of a binary Cohen coordinate and a full Hechler coordinate,
with finite support. In the extension, given a family $\mathcal X$
of at most $\mu$ sequences of reals in $2^\omega$ of length $\omega_1$,
there is one $I\subseteq\omega_1$ such that
\[
  I\ne\{\xi<\omega_1:x_\xi\in F\}
  \quad\text{for every }(x_\xi:\xi<\omega_1)\in\mathcal X
  \text{ and every }F_\sigma\text{ set }F.
\]
\end{lem}
\begin{proof}
We apply the opposite-bit argument of \cite{NoQ} simultaneously
to all the sequences. In a finite support ccc iteration, a name
for a real uses countably many conditions from deciding antichains.
Their supports are bounded below $\mu^+$. Coding the whole family
with its indexing by $\mu\cdot\omega_1=\mu$ reals, and using
regularity of $\mu^+$, places it at one bounded stage.
Work over that stage.
Take $\omega_1$ distinct later Cohen coordinates and let $\xi\in I$
exactly when the first bit at coordinate $\xi$ in this list is one.
Suppose one old sequence and one $F_\sigma$ set witness equality.
Fix the sequence, take a name for a real coding $F$ as a union of
closed sets, and take a condition in the generic forcing equality
for this sequence and this name. The code and the condition depend
on only countably many later Cohen coordinates. Indeed, use nice
names and recursively include the supports of the deciding
antichains for all real parameters, as in Lemma~\ref{submodel}.
First strengthen the condition into this presentation if necessary.
Only the condition and the code enter this support calculation.
The name for $I$ uses all the indicated first bits. Choose one
coordinate in the list outside the two countable supports.

Flip its first bit and keep the later coordinate generics unchanged.
This is a finite change of a Cohen real and leaves the intermediate
universe unchanged, so the same tail is generic. All names with the
chosen supports have unchanged values, by induction on their reading.
In particular, for a Hechler coordinate both the evaluated
stem and the bound in each supporting condition stay fixed.
Membership is then determined by the unchanged Hechler real
as in Lemma~\ref{convergence}. The chosen condition therefore
belongs to the changed generic. Membership of the
corresponding $x_\xi$ in the coded $F_\sigma$ has not changed,
but its selected bit has been reversed, a contradiction.
\end{proof}

\begin{lem}[A missing matrix]\label{missingmatrix}
In the extension of Lemma~\ref{omitted}, provided $\mu\geq\aleph_2$,
there is a subset of $\omega_1\times\omega_2$ outside
$\operatorname{Rect}(\omega_1,\omega_2)$. Consequently
Theorem~\ref{length}\textup{(iii)} implies \textup{(iv)} in the
model of Theorem~\ref{model}.
\end{lem}
\begin{proof}
For Kunen's failure of rectangle generation in the Cohen model
see \cite[discussion after Corollary 2.5 in the preprint]{LMsw}. Here we need
a rectangular array with only $\aleph_1$ rows and must allow all the
intervening Hechler steps.

Index distinct Cohen coordinates by $(\alpha,\beta)\in
\omega_1\times\omega_2$ in the ground model. Put $(\alpha,\beta)\in E$
if the corresponding first bit is one. If $E$ belongs to the
rectangle $\sigma$-algebra, it has a representation
\[
          (\alpha,\beta)\in E
          \quad\Longleftrightarrow\quad (x_\alpha,y_\beta)\in H
\]
for reals $x_\alpha,y_\beta\in 2^\omega$ and a Borel set
$H\subseteq 2^\omega\times 2^\omega$. Indeed, take countably many
generating rectangles for $E$ and code membership in their two
factors separately. The inverse images of Borel sets under the
resulting pair of maps form a $\sigma$-algebra containing these
rectangles.

Factor out the initial forcing. Take names for both sequences and a
real coding $H$, and a condition forcing the representation. Use
the countable supports described in Lemma~\ref{omitted} for this
condition, the code and each individual coordinate name of the
two sequences. For the latter, take in the ground model a nice
name for each entry, using a default value off the condition.
The union of the supports for the condition, the
code and all the $x_\alpha$ has size at most $\aleph_1$. Choose a
column $\beta$ none of whose designated Cohen coordinates belong
to that union. The support of $y_\beta$ is countable, so some row
$\alpha$ has its coordinate $(\alpha,\beta)$ outside this support
as well. Flip just this bit as in Lemma~\ref{omitted}. The condition
still belongs to the generic and $x_\alpha,y_\beta,H$ are unchanged.
The entry of $E$ has changed, a contradiction.

If \textup{(iv)} fails, the product for one side contains a copy
of $\omega_1\times\omega_2$ or its transpose. Restriction, relabelling
and transposition preserve membership in the corresponding rectangle
$\sigma$-algebras, giving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{model}]
Take $L$ to have one chain of type $\tau$ for each regular uncountable
$\tau<\mu$. Start with $\HH(L)$ and continue with $\lambda=\mu^+$
successive pairs of a binary Cohen coordinate and a Hechler
coordinate, using finite support. The iteration is ccc. There is a
dense presentation of size at most $\lambda$. Indeed the base size
is at most $\mu$, and at every step names for reals can be coded
by countable sequences of earlier conditions and integers.
In the ground model
\[
       \lambda\leq\lambda^\omega\leq\lambda^\mu
          =(2^\mu)^\mu=2^{\mu\cdot\mu}=\lambda .
\]
This is the only cardinal arithmetic assumption on the ground
model used in the construction.
Induction on stages, using finite supports at limits, gives the
bound. Counting nice names for subsets of $\mu$ now gives
$2^\mu\leq\lambda$ in the extension. The fresh Cohen reals give
$\cc\geq\lambda$, hence equality throughout.

Every family of at most $\mu$ reals appears at a bounded stage
by ccc and regularity of $\lambda$, using an enumeration by ordinals.
A later Hechler real dominates it. Thus $\bb=\dd=\lambda$.
Lemma~\ref{towers} gives (ii), in particular the tower at $\omega_1$.
This gives $\mathfrak p=\aleph_1$ by the countable diagonal argument.

Given a system as in (iii), reindex its vertices and sides by
ordinals below $\mu$ and choose actual representatives of the
parameters. All this data is coded by at most $\mu$ ordinals below
$\mu$ and $\mu$ reals, and has a name supported at a bounded stage.
Move further if needed to have $\mu$ distinct reals available. Fix distinct codes
for all sides and all pairs
$(v,\gamma)\in V\times\mu$ there and apply Proposition~\ref{cohen}
at a later Cohen coordinate. This proves (iii), including the
claim about parameters by the argument of Corollary~\ref{split}.
For the parameter statement alone one may take a one-vertex system
with set $\omega$.

For (iv), apply Lemma~\ref{omitted} to one injective sequence of length $\omega_1$.
Its range cannot be a $Q$-set. Every uncountable $Q$-set would
have a $Q$-subset of size $\aleph_1$, so there are none.

Representatives of a strong Q-sequence, viewed as reals,
form a $Q$-set. For any chosen subfamily use full traces on it
and empty traces on the rest. Membership in the subfamily is then
expressed by almost inclusion in one fixed set, an $F_\sigma$
condition. An isomorphism $\U_\nu\cong\U_\omega$ with $\nu>\omega$
would give a strong Q-sequence of length $\nu$ by transporting a
partition of $\nu$ into $\nu$ sets of size $\nu$.
This proves (iv). Finally, Proposition~\ref{tails} applied to (i)
and (iv) gives (v).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{count}]
The system, labels and countably many arrays of subsets of $\omega$
can be coded by at most $\mu$ reals and a relation on $\mu$.
As in the proof of Theorem~\ref{model}(iii), go to a bounded stage
containing these data and enough real codes, and use
Proposition~\ref{cohen} at a later coordinate. This proves (i).
The preservation of \eqref{pres} includes tests and subfamilies
appearing after the chosen coordinate.

For (ii) fix distinct pairs $(v_\xi,\gamma_\xi)\in V_d\times\lambda$
for $\xi<\omega_1$. To each proposed refinement associate the
sequence of characteristic functions of $B_{v_\xi,\gamma_\xi}$.
Use Lemma~\ref{omitted} once for this entire family of sequences.
Put $L_{v_\xi,\gamma_\xi}=A_{v_\xi}$ for $\xi\in I$ and take every
other entry empty. If one refinement realized this prescription,
its witness $R_d$ would satisfy
\[
          I=\{\xi<\omega_1:B_{v_\xi,\gamma_\xi}\subseteq^*R_d\}.
\]
Indeed copies are infinite, and those indexed outside $I$ have
finite intersection with $R_d$. Almost inclusion in $R_d$ is an
$F_\sigma$ condition, contrary to the choice of $I$.

Finally there are at most $(2^\omega)^{\mu\cdot\aleph_0}=2^\mu=\mu^+$
countable lists. Choose one refinement per list by (i). This gives
both upper bounds, and (ii) gives both lower bounds when it
applies. Otherwise every side of any one such refinement is at
most countable. Discarding earlier overlaps in an enumeration of
each side gives disjoint representatives there. Hence the refinement
realizes every prescription by the strong Q property.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{length}]
The construction of Theorem~\ref{model} supplies the bounded
stages and the value of $\bb$ needed in Lemma~\ref{longlists}.
Condition \textup{(iii)} applies to each of its sets $E_{d,n}$,
proving \textup{(i)}. Lemma~\ref{missingmatrix} gives
\textup{(iii)}$\Rightarrow$\textup{(iv)}, completing the equivalence.
\end{proof}

\smallskip\noindent\textbf{Uniformity of the finite errors.}
In Theorem~\ref{count}(i), for each prescription the equality
in \eqref{realizes} can be made exact beyond one integer common to
all copies. This follows from the odd positions in the proof of
Proposition~\ref{cohen}. If a side has $\aleph_1$
copies, take one prescription per copy, full on that copy and
empty everywhere else. A common cutoff for each prescription
would give every copy a point belonging to no other copy on its
side. There are only countably many points. Thus when all sides
have size at most $\aleph_1$ and one has size $\aleph_1$,
Theorem~\ref{length} realizes this list, but the cutoffs must be
allowed to depend on the copy.

When one side has $\mu$ copies in total, the lower bound in Theorem~\ref{count}(ii)
can also be seen from the absence of uncountable $Q$-sets alone.
Give each candidate its own disjoint block of $\aleph_1$ indices
on that side. On its block some subfamily cannot be separated
from the rest, since almost inclusion is $F_\sigma$. Combine these
requirements across the disjoint blocks. Lemma~\ref{omitted} also
handles $\mu$ candidates on just $\aleph_1$ indices, as in the
next application.

\begin{cor}\label{gapcount}
In the same extension, fix $X$ as in Theorem~\ref{osc} with
$\aleph_1\leq\abs X\leq\mu$. For the two sides of the binary tree
and $\omega$ copies per vertex, consider refinements satisfying
\eqref{pres} and almost disjointness on each side. A refinement
accommodates an assignment as in Theorem~\ref{osc}(ii) if the maps
in that assertion exist for this assignment. The least size of a
list of dense assignments that no single refinement accommodates is
\[
  \begin{cases}
  \aleph_2 & \text{if }\abs X=\aleph_1,\\
  \aleph_1 & \text{if }\aleph_2\leq\abs X\leq\mu.
  \end{cases}
\]
The least size of a family of refinements covering all individual
assignments is $\mu^+$.
\end{cor}
\begin{proof}
For each assignment and each bit prescribe the full or empty set
on each copy according to that bit. For a list shorter than the
stated cardinal, Theorem~\ref{length} applies to the combined list,
since each assignment contributes just countably many bits.
The proof of Theorem~\ref{osc}(i)$\Rightarrow$(ii) now gives the
maps, including oscillation, for each assignment separately.

At the stated cardinal $\tau$ take a relation on $X\times\tau$
outside the rectangle $\sigma$-algebra by Lemma~\ref{missingmatrix},
transposing if necessary. At assignment $\xi$ use its $\xi$th column
as the first bits of the limits for label zero on side zero.
Use arbitrary remaining bits, and fill the positive labels at each
vertex by a fixed countable dense list. If one refinement worked,
the first bits of its maps on side zero would witness the relation
by almost inclusion, as in Theorem~\ref{length}(ii)$\Rightarrow$(iii).
This is impossible.

For the family bound fix at most $\mu$ candidate refinements and
$\omega_1$ distinct branches of $X$. Use the construction of
Theorem~\ref{count}(ii) on side zero and label zero on these
branches. Encode the obstructing bits as the first bits of the
assigned limits there. Fill the positive labels at each vertex by a
fixed countable dense list. Convergence on the selected copies would
realize the obstructing bits by the first bit of $h_0$, which Lemma~\ref{omitted}
forbids by the choice of the bits. There are at most
$2^\mu=\mu^+$ assignments, proving equality.
\end{proof}

\section{Cofinality and the order of the sections}\label{cofs}

Theorem~\ref{model}(v) leaves room for more precise necessary
conditions outside that extension. We return to the common
annihilator of $\cf\nu$ disjoint nonzero elements. Its cofinality
depends on both the sizes and the locations of sections.
Throughout this section $\nu$ is singular and $\theta=\cf\nu$.
Set
\[
  P_\nu=\bigl(([\nu]^{<\nu})^\theta,\subseteq^*\bigr),
  \qquad
  F\subseteq^* G\ \Longleftrightarrow\
  (\exists a<\theta)(\forall i\geq a)\ F(i)\subseteq G(i).
\]
We identify eventually equal sequences. A map of directed sets
will be called cofinal if its range is cofinal. Monotone cofinal maps in both
directions in particular give Tukey equivalence.

\begin{thm}\label{tukey}
There are monotone cofinal maps in both directions between
$\J_{\nu,\theta}$ and $P_\nu$. In addition, $P_\nu$ embeds into
$\J_{\nu,\theta}$ as an ordered set with a monotone left inverse.
\end{thm}
\begin{proof}
Identify each $X_i$ with $\nu$. Taking the sections $F(i)$ as subsets
of the rows and adjoining the unused part of the ground set defines
a monotone cofinal map $P_\nu\to\J_{\nu,\theta}$. A bounded set of
exceptional rows has total error less than $\nu$.

Partition each row $X_i$ into $\nu$ blocks $L_{i,\gamma}$ of size
$\rho_i$, using the increasing cofinal sequence from
Section~\ref{thin}. Set
\[
 B(F)=\left[\bigcup_{i<\theta}\bigcup_{\gamma\in F(i)}L_{i,\gamma}\right],
 \qquad
 R([D])(i)=\{\gamma<\nu:\abs{D\cap L_{i,\gamma}}=\rho_i\}.
\]
Each section in both constructions is small. We read $R([D])$
as an eventual equality class. A global error of size
$<\nu$ has size $<\rho_i$ for all sufficiently large $i$. Thus $R$
is well defined and monotone, and $B$ is monotone for the same
bounded-row reason as above. Since $RB$ is the identity, $B$ is
an order embedding and $R$ is cofinal.
\end{proof}

Define $\R_\nu$ to be the collection of families $\mathcal A$ of at
most $\theta$ members of $[\nu]^{<\nu}$. Order them by
\[
   \mathcal A\pre\mathcal B\quad\Longleftrightarrow\quad
      (\forall A\in\mathcal A)(\exists B\in\mathcal B)\ A\subseteq B .
\]
This preorder records which families of small sets can be covered
by the same list of small sets, without specifying the order of the list.

\begin{thm}\label{cof}
For every singular $\nu$,
\[
   \cof\J_{\nu,\theta}=\max\{\dd_\theta,\cof\R_\nu\}.
\]
Suppose in addition that
\begin{equation}\label{localcover}
 \cof([\beta]^{\leq\lambda},\subseteq)\leq\nu
  \quad\text{for all cardinals }\beta<\nu,\quad\theta\leq\lambda<\nu .
\end{equation}
Then $\cof\R_\nu=\cof([\nu]^{\leq\theta},\subseteq)$.
\end{thm}
\begin{proof}
By Theorem~\ref{tukey} it suffices to compute $\cof P_\nu$. The
section sizes give the lower bound $\dd_\theta$, since their indices
in $(\rho_a:a<\theta)$ realize all functions and are monotone for
eventual inclusion. Given any family in $\R_\nu$, list its members
with repetitions or empty entries in $\theta$ places and take
cumulative unions. Every cumulative union before $\theta$ is small.
Any eventual upper bound in $P_\nu$ has a range covering each listed
member by inclusion. Thus the ranges of representatives of a cofinal
family in $P_\nu$ are cofinal in $\R_\nu$.

Conversely, fix a cofinal family in $\R_\nu$ and a dominating family
in $\theta^\theta$. For each pair $(\mathcal A,g)$ of their members
use the sequence
\[
   F_{\mathcal A,g}(i)=\bigcup\{A\in\mathcal A:\abs A\leq\rho_{g(i)}\}.
\]
Every section is small. Given $F\in P_\nu$, first choose $\mathcal A$
covering its range, then for each $i$ choose one $A_i\in\mathcal A$
containing $F(i)$. Take $g$ eventually dominating the size indices
of these $A_i$. This gives the desired bound and the first equality.

Assume \eqref{localcover} and put
$\chi=\cof([\nu]^{\leq\theta},\subseteq)$. We have $\chi>\nu$.
Indeed, divide any proposed family of at most $\nu$ sets into
$\theta$ groups of size $<\nu$. Pick one point of $\nu$ outside
the union of each group. The resulting set is covered by no member.
For a cofinal family in $\R_\nu$, every set of size $\leq\theta$
is contained in some entry of some member. By \eqref{localcover} each
entry has a cofinal family of subsets of size at most $\theta$ with
at most $\nu$ members. Consequently
$\chi\leq\nu\cdot\cof\R_\nu$, so $\chi\leq\cof\R_\nu$.

For the other direction, choose cofinal families in
$[\rho_a]^{\leq\rho_b}$ of size at most $\nu$ for all $a,b<\theta$.
Code their members by ordinals below $\nu$. For each $C$ in a cofinal
family of size $\chi$ in $[\nu]^{\leq\theta}$, form the unions of
all sets coded in $C$ of size at most $\rho_b$, one union for each
$b<\theta$. These $\theta$ unions are small and form a member of
$\R_\nu$. Given $\mathcal A\in\R_\nu$, for each $A\in\mathcal A$
choose $b$ with $\abs A\leq\rho_b$, and cover each $A\cap\rho_a$
by a coded member for $(a,b)$. At most $\theta$ codes were used.
A single $C$ contains them all, so the resulting family covers
$\mathcal A$.
\end{proof}

\begin{cor}\label{alephomega}
For $\nu=\aleph_\omega$ we have
\[
  \cof\J_{\nu,\omega}
   =\max\{\dd,\cof([\aleph_\omega]^{\leq\aleph_0},\subseteq)\}.
\]
\end{cor}
\begin{proof}
For finite $m,k$, the poset $[\aleph_m]^{\leq\aleph_k}$ has a cofinal
family of size at most $\aleph_m$. If $m\leq k$, use the whole set.
Otherwise each allowed set is bounded by regularity, so apply induction
on $m$ in every proper initial segment. This proves \eqref{localcover}.
\end{proof}

\begin{cor}\label{cofapp}
Suppose $\theta$ is regular, $\theta<\mu$ and $\U_\theta\cong\U_\mu$.
Then $\cof\R_\mu\leq\dd_\theta$. In particular, if
$\U_\omega\cong\U_{\aleph_\omega}$, then
$\cof([\aleph_\omega]^{\leq\aleph_0},\subseteq)\leq\dd$.
\end{cor}
\begin{proof}
Theorem~\ref{general} gives $\cf\mu=\theta$. Transport the common
annihilator of $\theta$ rows. The regular calculation in
Section~\ref{thin} gives cofinality $\dd_\theta$ on the smaller side.
Apply Theorem~\ref{cof} and Corollary~\ref{alephomega} on the larger
side.
\end{proof}

\section{Cofinalities away from aleph fixed points}\label{pcfpart}

We now obtain an exact value without the local covering hypothesis
\eqref{localcover}. The proof gives more than cofinality. It supplies
a sequence of any prescribed regular length up to the calculated
cardinal, with a bound on how many terms one element can dominate.

Suppose $\nu=\aleph_\alpha$ is singular and $\alpha<\nu$. Put
$\sigma=\abs\alpha$ and $\theta=\cf\nu$. Then
$\omega\leq\theta\leq\sigma<\nu$. For $\sigma\leq\rho<\nu$ a cardinal,
let $a_\rho=(\rho,\nu)\cap\mathrm{Reg}$ and put
\[
  \Lambda_\nu=
   \min_{\sigma\leq\rho<\nu}
          \cof\bigl([\nu]^{\leq\rho},\subseteq\bigr).
\]
Here $\mathrm{Reg}$ is the class of infinite regular cardinals.
For a set $a$ of regular cardinals, $\operatorname{pcf}(a)$ denotes
the cofinalities of the products $\prod_{t\in a}t$ modulo ultrafilters
on $a$.

\begin{thm}\label{spectrum}
Under these assumptions,
\[
 \cof\R_\nu=\cof([\nu]^{<\nu},\subseteq)=\Lambda_\nu,\qquad
 \cof\J_{\nu,\theta}=\max\{\dd_\theta,\Lambda_\nu\}.
\]
For every regular $\tau$ with $\nu<\tau\leq\Lambda_\nu$ there is a
sequence $(b_\xi:\xi<\tau)$ in $\J_{\nu,\theta}$ such that for every
$b$ in this ideal,
\[
                 \abs{\{\xi<\tau:b_\xi\leq b\}}<\tau .
\]
\end{thm}
\begin{proof}
\emph{The upper bound.}
Choose $\rho$ attaining the minimum and a cofinal family
$\mathcal C$ of size $\Lambda_\nu$ in $[\nu]^{\leq\rho}$.
For every cardinal $\sigma\leq\gamma<\nu$ we can list at most
$\nu$ sets of size at most $\gamma$ so that every subset of $\nu$
of size at most $\gamma$ is covered by the union of at most
$\sigma$ entries on this list.

To verify the assertion, fix a bijection from each nonempty ordinal
$\beta\leq\nu$ onto its cardinality. Use the same bijections
throughout. For an ordinal of size at most $\gamma$, take the
whole ordinal. On a regular cardinal $\zeta>\gamma$ every allowed
set is contained in a proper initial segment, which can be treated
using its smaller cardinality. On a singular cardinal
$\gamma<\zeta\leq\nu$, split the task over a fixed cofinal sequence
of proper initial segments. There are at most $\sigma$ of these,
since a singular $\aleph_\delta\leq\aleph_\alpha$ has limit index
$\delta$ and $\cf(\aleph_\delta)=\cf\delta\leq\abs\alpha$. This is an induction on cardinals. At a regular
step the list includes pullbacks of the earlier lists for all proper
initial segments, and at a singular step it includes those for the
fixed sequence. Each list has size at most $\nu$ and the number of
entries needed for any one set stays at most
$\sigma\cdot\sigma=\sigma$.

Assign codes below $\nu$ to the entries on all lists together.
Fix cardinals $\gamma_i$ cofinal in $\nu$, $i<\theta$, with
$\gamma_i\geq\sigma$. For each $C\in\mathcal C$ and $i<\theta$
take the union $U_{C,i}$ of all entries coded in $C$ of size at
most $\gamma_i$. Its size is at most $\max\{\rho,\gamma_i\}<\nu$.
For any $\mathcal A\in\R_\nu$, each member is covered by at most
$\sigma$ entries on one suitable list for a $\gamma_i$. The total
number of codes is at most $\theta\cdot\sigma=\sigma$, so a single
$C\in\mathcal C$ contains all of them. The families
$\{U_{C,i}:i<\theta\}$ are therefore cofinal in $\R_\nu$.

\smallskip\noindent\emph{A sequence of small sets.}
We use two pcf theorems of Shelah in the formulation of Abraham
and Magidor \cite[Theorems 3.9 and 5.11]{AM}. Since
$\abs{a_\rho}\leq\sigma\leq\rho<\min a_\rho$, the set $a_\rho$
is a progressive interval and
\[
 \operatorname{pcf}(a_\rho)\text{ is an interval of regular cardinals},
 \qquad
 \max\operatorname{pcf}(a_\rho)
          =\cof([\nu]^{\leq\rho},\subseteq).
\]
For the second identity \cite[Theorem 5.11]{AM} uses sets of size
exactly $\rho$. These form a cofinal suborder of the displayed order.
The estimate for $\abs{a_\rho}$ verifies the size hypothesis
at every $\rho$ used here. Since each of the cofinalities in
the minimum is a maximum of possible cofinalities, the minimum
$\Lambda_\nu$ is regular. It is larger than $\nu$,
since the maximum for each interval is at least its singular
supremum $\nu$ and must be regular.

Fix regular $\nu<\tau\leq\Lambda_\nu$ and choose
$\rho_i\geq\sigma$, $i<\theta$, cofinal in $\nu$. For each $i$,
$\tau\in\operatorname{pcf}(a_{\rho_i})$. Take an ultrafilter $D_i$
witnessing this, and functions $(h^i_\xi:\xi<\tau)$ whose classes
are strictly increasing and cofinal in the corresponding linearly
ordered product modulo $D_i$. Set
\[
                    W_\xi=\bigcup_{i<\theta}\ran h^i_\xi .
\]
Each $W_\xi$ has size at most $\sigma$. If $F\in[\nu]^{<\nu}$, take
$i$ with $\rho_i>\abs F$. The function
$t\mapsto\sup(F\cap t)+1$ belongs to $\prod_{t\in a_{\rho_i}}t$
by regularity. Whenever $W_\xi\subseteq F$, it strictly dominates
$h^i_\xi$ in every coordinate. Therefore
\begin{equation}\label{capture}
           \abs{\{\xi<\tau:W_\xi\subseteq F\}}<\tau.
\end{equation}
Using a product for each $i$ avoids any need to assume that the
ultrafilters concentrate on final segments.

\smallskip\noindent\emph{The lower bound and the ideal.}
Take $\tau=\Lambda_\nu$ in \eqref{capture}. Regularity gives
$\cof([\nu]^{<\nu},\subseteq)\geq\Lambda_\nu$. Conversely, the union
of a cofinal family in $\R_\nu$ is cofinal in $[\nu]^{<\nu}$.
It has at most $\theta$ times as many members. This proves both
equalities for the covering orders. Theorem~\ref{cof} gives the
formula for the ideal.

For general $\tau$ apply the embedding $B$ of Theorem~\ref{tukey}
to the constant sequences with value $W_\xi$, obtaining $b_\xi$.
If $b_\xi\leq b$, then $W_\xi$ is contained eventually in the
sections of $R(b)$. By \eqref{capture} each section accounts
for fewer than $\tau$ indices. There are $\theta<\tau$ sections,
so regularity proves the assertion.
\end{proof}

\begin{rem}
For $\nu=\aleph_\omega$, Corollary~\ref{alephomega} needed only
finite induction. The pcf argument now supplies sequences at every
regular length between $\aleph_{\omega+1}$ and
$\cof([\aleph_\omega]^{\leq\aleph_0},\subseteq)$.
At an aleph fixed point the bound $\sigma<\nu$ on the number of
regular cardinals used in the proof is unavailable.
\end{rem}

\subsection*{Transport to the larger algebra}

The sequences just obtained carry more information than their
lengths alone. Once transported to a larger algebra, the number
of terms becomes small enough for Lemma~\ref{profile}. It then
suffices to remember one function per term.

\begin{lem}\label{link}
Let $\kk<\mu$ be singular cardinals of the same cofinality $\theta$
with $\U_\kk\cong\U_\mu$. Suppose $\kk<\tau\leq\mu$ is regular and
$\J_{\kk,\theta}$ has a sequence of length $\tau$ such that each
upper bound in the ideal dominates fewer than $\tau$ terms.
Then there are functions $p_\xi\in\theta^\theta$, $\xi<\tau$,
with
\[
        \abs{\{\xi<\tau:p_\xi\leq^* g\}}<\tau
                        \qquad(g\in\theta^\theta).
\]
In particular $\dd_\theta\geq\tau$.
\end{lem}
\begin{proof}
Transport the rows and the sequence to $\U_\mu$. Disjointify the
$\theta$ row representatives and take the section-size functions of
the transported sequence. Any $\tau$ of these functions bounded
by one $g$ would, by Lemma~\ref{profile} and $\tau\leq\mu$, give
a common upper bound for the corresponding terms. Pulling that bound
back is impossible. A dominating family of size $<\tau$ cannot cover
all the functions, by regularity.
\end{proof}

\begin{cor}\label{dstrong}
If $\kk<\mu$ and $\U_\kk\cong\U_\mu$ with common cofinality
$\theta$, then $\dd_\theta\geq\kk^+$. In fact
$\dd_\theta>\mu$ unless $\kk$ is a singular aleph fixed point.
\end{cor}
\begin{proof}
The regular case was proved in Theorem~\ref{general}.
For singular $\kk$ use Lemmas~\ref{scale} and~\ref{link} with
$\tau=\kk^+$. Now assume $\kk=\aleph_\alpha$ with $\alpha<\kk$.
Suppose towards a contradiction that $\dd_\theta\leq\mu$.
Since $\cf(\dd_\theta)>\theta$, we have $\dd_\theta<\mu$.
Indeed a dominating family cannot be a union of at most $\theta$
smaller families. For each of these take a function $g_i$ escaping it,
indexing by $i<\theta$ with repetitions. The function
$j\mapsto\sup_{i\le j}g_i(j)$ eventually dominates each $g_i$
by regularity, and so escapes the entire family.

By Lemma~\ref{scale} at $\mu$, the cofinality of
$\J_{\mu,\theta}$ is at least $\mu^+$. Under the isomorphism it
equals the cofinality of $\J_{\kk,\theta}$. By Theorem~\ref{spectrum}
this forces $\Lambda_\kk>\mu$. The same theorem now provides a
sequence for $\tau=(\dd_\theta)^+\leq\mu$. Lemma~\ref{link} gives
$\dd_\theta\geq(\dd_\theta)^+$, the required contradiction.
\end{proof}

\section{The exceptional case and covering numbers}\label{fixed}

We give a restriction on the remaining case of
Corollary~\ref{dstrong}. The argument works at arbitrary singular
cardinals. It relates a failure of the bound for $\dd_\theta$ to a
failure of Shelah's covering versus pseudopower equality at
countable cofinality. We do not assume that equality in proving
the implication. The distinction between covers by finitely many
sets and covers by countably many sets will enter twice in
Theorem~\ref{reduce}.

Fix a singular $\kk$ with $\cf\kk=\theta$. Say that a regular
$t>\kk$ belongs to $S$ if there are $\mathcal A_\xi\in\R_\kk$,
$\xi<t$, such that
\begin{equation}\label{sparse}
    \abs{\{\xi<t:\mathcal A_\xi\pre\mathcal B\}}<t
                    \qquad(\mathcal B\in\R_\kk).
\end{equation}
Every such $t$ is at most $\cof\R_\kk$, by regularity. Put
\[
  \chi=\min\{t>\kk:t\text{ is regular and }t\notin S\},\qquad
  L=\sup\bigl(\{\kk\}\cup((\kk,\chi)\cap\mathrm{Reg})\bigr).
\]
We have $\kk^+\in S$ by the scale argument in
Lemma~\ref{scale}. Indeed, take the singleton lists
$\{\ran h_\alpha\}$ there. Each small set contains fewer than
$\kk^+$ of these ranges, and the same holds for a list of $\theta$
small sets by regularity. Thus $L\leq\cof\R_\kk$, and every regular cardinal strictly between
$\kk$ and $L$ belongs to $S$. We allow $L=\chi$ when $\chi$ is
a regular limit cardinal.

\begin{lem}\label{compose}
Each $t\in S$ is the length of a sequence in $\J_{\kk,\theta}$
as in Lemma~\ref{link}. If $a$ is a nonempty subset of $S$ of size
at most $\theta$, and $t$ is the true cofinality of $\prod a$
modulo a proper ideal on $a$, then $t\in S$.
\end{lem}
\begin{proof}
List each $\mathcal A_\xi$ in $\theta$ places, padding with empty
entries, and let $F_\xi(i)$ be the union through place $i$.
The sections are small by $\cf\kk=\theta$. Apply the block embedding
$B$ of Theorem~\ref{tukey}. If $B(F_\xi)\leq b$, then
$F_\xi\subseteq^* R(b)$. Thus $\mathcal A_\xi$ is covered by the
range of a fixed representative of $R(b)$. This proves the first
assertion by \eqref{sparse}.

For each $r\in a$ fix witnesses
$(\mathcal A^r_\beta:\beta<r)$ to $r\in S$. Let
$(f_\xi:\xi<t)$ be strictly increasing and cofinal modulo the ideal.
Here $t\geq\min a$, since smaller families are bounded pointwise.
Form
\[
            \mathcal D_\xi=\bigcup_{r\in a}
                               \mathcal A^r_{f_\xi(r)}.
\]
There are at most $\theta$ entries in $\mathcal D_\xi$. For fixed
$\mathcal B\in\R_\kk$ the function
\[
    r\longmapsto
     \sup\{\beta+1:\beta<r,\ \mathcal A^r_\beta\pre\mathcal B\}
\]
belongs to $\prod a$ by regularity and \eqref{sparse}. It strictly
dominates $f_\xi$ pointwise whenever $\mathcal D_\xi\pre\mathcal B$.
These indices are bounded in $t$, as required.
\end{proof}

We recall the precise pcf input. For singular $\lambda$ and regular
$\omega\leq\sigma\leq\cf\lambda<\zeta<\lambda$, write
$\cov(\lambda,\lambda,\zeta,\sigma)$ for the least size of a family
in $[\lambda]^{<\lambda}$ such that each set of size $<\zeta$ is
contained in the union of fewer than $\sigma$ members. For
$\sigma=\omega$ one may equivalently use one member, by closing
under finite unions. In the notation of \cite[Section 1.4]{Eis},
$\ppx_{\Gamma(\zeta,\sigma)}(\lambda)$ is the supremum of the regular
cardinals represented at $\lambda$ by a progressive cofinal set $a$
of regular cardinals below $\lambda$ of size $<\zeta$ and a
$\sigma$-complete ideal extending the bounded ideal on $a$.
Here progressive means $\abs a<\min a$. The represented cardinal
must be the true cofinality of the product modulo the ideal and
equal $\max\operatorname{pcf}(a)$. In particular the representation
includes a strictly increasing cofinal sequence modulo the ideal.
We write $\ppx(\lambda)$ for the case $(\zeta,\sigma)=
((\cf\lambda)^+,\omega)$.

By the no holes conclusion \cite[(1.4.9)]{Eis}, representability
at fixed parameters passes to every smaller regular cardinal above
$\lambda$. Shelah's covering theorem
\cite[Theorem 1.5.1]{Eis} gives
\begin{equation}\label{cvp}
       \ppx_{\Gamma(\zeta,\sigma)}(\lambda)
           \leq\cov(\lambda,\lambda,\zeta,\sigma),
\end{equation}
with equality for $\sigma>\omega$. See also \cite{EisNew} for
another proof in the uncountable completeness setting. At countable
cofinality we also
use $\cov(\lambda,\lambda,\omega_1,\omega)=\ppx(\lambda)$ when
$\lambda$ is not an aleph fixed point
\cite[Note 7.11 and Notation $-1.1$]{Sh}.

\begin{lem}\label{ppbounds}
We have
\begin{align*}
 \ppx_{\Gamma(\rho^+,\omega)}(\kk)&\leq L
                               &&(\theta\leq\rho<\kk),\\
 \ppx_{\Gamma(\theta^+,\omega)}(\lambda)&\leq L
               &&(\kk<\lambda\leq L,\ \cf\lambda\leq\theta).
\end{align*}
Here $\rho$ and $\lambda$ denote cardinals.
\end{lem}
\begin{proof}
First suppose $t$ is represented at $\kk$ on $a$ as above with
$\abs a\leq\rho$. Let $(f_\xi:\xi<t)$ be the witnessing scale.
Set $\mathcal A_\xi=\{\ran f_\xi\}$, which belongs to $\R_\kk$.
For any $F\in[\kk]^{<\kk}$ the function $r\mapsto\sup(F\cap r)+1$
on $r>\abs F$ in $a$, extended by zero elsewhere, is a product
element. Since the ideal contains bounded sets, it dominates
$f_\xi$ modulo the ideal whenever $\ran f_\xi\subseteq F$.
Only boundedly many $\xi$ qualify. Taking $\theta<t$ such sets
$F$ proves \eqref{sparse}. Thus $t\in S$.

In the second case restrict the representation to $r>\kk$.
The discarded coordinates are bounded in $\lambda$, so restriction
preserves the scale. All remaining $r$ lie in $S$ and there are at
most $\theta$ of them. Lemma~\ref{compose} applies. In either case
a represented $t>L$ would satisfy $t\geq\chi$, and the no holes
conclusion would give a representation of $\chi$ at the same
parameters, since the base cardinal is singular and at most $L$.
This contradicts $\chi\notin S$.
\end{proof}

\begin{thm}\label{reduce}
With $L$ and $\theta$ as above, suppose $\theta>\omega$ or that
\begin{equation}\label{basecov}
   \cov(\kk,\kk,\rho^+,\omega)\leq L
                   \quad\text{for every cardinal }\theta\leq\rho<\kk .
\end{equation}
Then
\[
 L\leq\cof\R_\kk\leq
 M:=\max\left\{L,\ \sup_{\substack{\kk<\lambda\leq L\\
                              \cf\lambda=\omega}}
                     \cov(\lambda,\lambda,\omega_1,\omega)\right\}.
\]
\end{thm}
\begin{proof}
We first cover small subsets of $\kk$ by entries indexed by
$L$. We then cover the sets of indices and truncate twice by
size. The first truncation controls the number of codes, the
second the sizes of the sets they denote.
\smallskip\par\noindent\emph{The first cover.} Choose a family
$(E_\alpha:\alpha<L)$ in $[\kk]^{<\kk}$ such that every small set is
covered by countably many entries. For $\theta=\omega$ use
\eqref{basecov} to obtain a cover by \emph{finitely} many entries
for each small set. For $\theta>\omega$ use Lemma~\ref{ppbounds} and
\eqref{cvp} with $\sigma=\omega_1$, noting that stronger completeness
only decreases the pseudopower. In this application
$\omega_1\leq\theta<\rho^+<\kk$. Combine the families for all
$\rho$ and repeat entries if necessary.

\smallskip\noindent\emph{Covering sets of codes.}
There is a family $(C_\beta:\beta<L)$ of subsets
of $L$ of size $<\kk$ such that every subset of $L$ of size
$\leq\theta$ is covered by countably many $C_\beta$. For
$\theta=\omega$ use singletons. Otherwise argue by induction on
cardinals $\kk\leq\lambda\leq L$ with the same bound $L$ on the
size of the family. At $\kk$ the first step suffices. For
$\cf\lambda>\theta$ use all proper initial segments, pulling
back the families for their cardinalities by fixed bijections.
For $\cf\lambda=\omega$ use a countable cofinal sequence of
proper initial segments. Sets of size below $\kk$ may always
be taken whole. In the remaining case
$\omega_1\leq\cf\lambda\leq\theta$, Lemma~\ref{ppbounds} and
\eqref{cvp} give
\[
         \cov(\lambda,\lambda,\theta^+,\omega_1)\leq L .
\]
On each of the at most $L$ sets in this cover, apply the induction
hypothesis to its cardinality. Each set of size at most $\theta$
lies in the union of countably many selected sets. Each intersection with one of these sets is covered by
countably many earlier entries. This proves the claim.

\smallskip\noindent\emph{Covering countable collections.}
Take a family $\mathcal H\subseteq[L]^{<\kk}$ of size at
most $M$ containing every countable subset of $L$ in one member.
To see that this exists, again induct on $\kk\leq\lambda\leq L$.
At $\kk$ use boundedness for $\theta>\omega$ and
\eqref{basecov} for $\theta=\omega$. At uncountable cofinality
use proper initial segments. At countable cofinality above $\kk$
use the corresponding cover in the definition of $M$, closed
under finite unions, and apply induction inside each member.
At most $M\cdot M=M$ sets are needed.

\smallskip\noindent\emph{The two truncations.}
A union of $\abs H$ small sets for $H\in\mathcal H$ might have
size $\kk$. Fix increasing infinite cardinals $\rho_i$ cofinal
in $\kk$, $i<\theta$, and truncate the unions by taking
\[
       Q_{H,i}=\bigcup\{C_\beta:\beta\in H,\ \abs{C_\beta}\leq\rho_i\}.
\]
Each $Q_{H,i}$ is small, and a countable collection of selected
$C_\beta$ has bounded sizes when $\theta>\omega$. For
$\theta=\omega$ the same conclusion holds for singletons. By the
choice of $\mathcal H$ the countably many selected indices all
lie in one $H$. Thus every set of at most $\theta$ first-step codes lies in
some $Q_{H,i}$ and there are at most $M$ such sets $Q_{H,i}$.

For each such $Q=Q_{H,i}$ take the member of $\R_\kk$ consisting of
\[
       \bigcup\{E_\alpha:\alpha\in Q,\ \abs{E_\alpha}\leq\rho_j\}
                                      \qquad(j<\theta).
\]
For a given $\mathcal A\in\R_\kk$ choose for each member countably
many first-step codes covering it, using only finitely many when
$\theta=\omega$. All the codes fit into a single $Q$. For each
member separately the sizes of its chosen entries are bounded
below $\kk$, by the cofinality assumption or by finiteness.
Consequently the displayed family covers $\mathcal A$. This proves
the upper bound.
\end{proof}

\begin{cor}\label{fixedcor}
Suppose $\kk<\mu$, $\U_\kk\cong\U_\mu$ and $\dd_\theta\leq\mu$ for
the common cofinality $\theta$. Then $\kk=\aleph_\kk$ is singular,
$L\leq\dd_\theta<\mu$, and at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\theta=\omega$ and for some $\omega\leq\rho<\kk$,
\[
       \ppx_{\Gamma(\rho^+,\omega)}(\kk)\leq L
                      <\cov(\kk,\kk,\rho^+,\omega).
\]
\item There is an aleph fixed point $\lambda$ of countable
cofinality with $\kk<\lambda\leq L$ and
\[
         \ppx(\lambda)\leq L<\mu
                      <\cov(\lambda,\lambda,\omega_1,\omega).
\]
\end{enumerate}
In particular the bound $\dd_\theta>\mu$ holds in full generality
if \eqref{cvp} is an equality at countable cofinality for all
the indicated parameters.
\end{cor}
\begin{proof}
Corollary~\ref{dstrong} and its proof give the assertion about $\kk$
and $\dd_\theta<\mu$. If $L>\dd_\theta$, the regular cardinal
$(\dd_\theta)^+$ belongs to $S$ since it is at most $L$ and
$L=\chi$ is possible only for a regular limit. Lemmas~\ref{compose}
and~\ref{link} contradict the definition of $\dd_\theta$.
Thus $L\leq\dd_\theta$. Transport of the annihilator and Theorem~\ref{cof} give
\[
  \max\{\dd_\theta,\cof\R_\kk\}=\cof\J_{\kk,\theta}
     =\cof\J_{\mu,\theta}\geq\mu^+,
\]
where the inequality follows from Lemma~\ref{scale}. Hence
$\cof\R_\kk>\mu$. If $\theta=\omega$ and \eqref{basecov} fails,
Lemma~\ref{ppbounds} gives (i). Otherwise Theorem~\ref{reduce}
yields a $\lambda$ as in (ii), using Lemma~\ref{ppbounds} and the
non-fixed-point equality following \eqref{cvp}.
\end{proof}

This reduction also gives an unconditional conclusion inside the
fixed point case.

\begin{cor}\label{nextfixed}
Let $\kk$ be a singular aleph fixed point with
$\theta=\cf\kk>\omega$, and let $\delta$ be the least aleph fixed
point above $\kk$. If $\kk<\mu\leq\delta$ and
$\U_\kk\cong\U_\mu$, then $\dd_\theta>\mu$.
\end{cor}
\begin{proof}
Otherwise Corollary~\ref{fixedcor}(ii) supplies an aleph fixed
point strictly between $\kk$ and $\mu$, since (i) requires
$\theta=\omega$. This contradicts the choice of $\delta$.
\end{proof}

For instance, take $\mu=\aleph_{\kk+\theta}$, using ordinal
addition in the index. Then $\cf\mu=\theta$ and
$\kk<\mu<\aleph_{\kk^+}\leq\delta$. The bound for this pair
requires no extra covering hypothesis.

\section{Open questions}\label{questions}

\begin{question}[Uniform Katowice problem]
Is it consistent with ZFC that $\U_\omega\cong\U_\mu$ for some
uncountable cardinal $\mu$?
\end{question}
By Theorem~\ref{main}, the only possible candidate in a given universe
has $\cf\mu=\omega$ and $\mu^+=\bb$. Theorem~\ref{model} shows that the
cardinal equalities, tower lengths and preservation of separation
can all hold without an isomorphism.

\begin{question}[One binary tree gap]
In a model satisfying Theorem~\ref{model}(i)--(iii), can there be an
$X\subseteq 2^\omega$ of size $\aleph_1$ as in Theorem~\ref{osc}
and a single refinement of its two sides with $\omega$ copies per
vertex preserving \eqref{pres} and satisfying Theorem~\ref{osc}(ii)
for every dense assignment?
\end{question}
Corollary~\ref{gapcount} allows the refinement to depend on a list
of $\aleph_1$ assignments in our extension. A stronger objective is
to obtain $\mu$ copies with arbitrary traces on each side.

\begin{question}[Strong Q families]
Can Theorem~\ref{model}(i)--(iii) hold with strong Q refinements
on each side for every system in (iii) and towers with strong Q
successive differences for every length in (ii)?
\end{question}

\begin{question}[Uncountable regular cardinals]
If $\theta$ is uncountable regular, $\theta<\mu$ and
$\U_\theta\cong\U_\mu$, must $\bb_\theta=\mu^+$?
\end{question}
Theorem~\ref{general} gives the upper bound. The last-point
argument of Lemma~\ref{lower} applies at $\omega$.

\begin{question}[Singular aleph fixed points]
Suppose $\kk=\aleph_\kk$ is singular, $\theta=\cf\kk$,
$\kk<\mu$ and $\U_\kk\cong\U_\mu$. Does $\dd_\theta>\mu$
follow in ZFC without additional covering assumptions?
\end{question}
Corollary~\ref{fixedcor} isolates the possible failures of covering
versus pseudopower equality. Corollary~\ref{nextfixed} settles the
case of uncountable cofinality up to the next aleph fixed point.

\end{document}